\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}
\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{berge-fulkerson-cycle-permutation}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{berge-fulkerson-cycle-permutation}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}

\declaretheorem[name=Lemma,sibling=theorem]{lemma}

\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{berge-fulkerson-cycle-permutation}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{berge-fulkerson-cycle-permutation}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{berge-fulkerson-cycle-permutation}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{berge-fulkerson-cycle-permutation}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}% (\prevgraf reads as 0 inside \write)
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@C20\endcsname{%
  fcescob.
  \href{https://github.com/fcescob/bf-c20/blob/main/PROOF.md}{\emph{Berge--Fulkerson covers from a spoke-alternating circuit of length at most 20}}.
  GitHub repository \texttt{fcescob/bf-c20} (4 September 2026).}
\expandafter\def\csname paper@CH67\endcsname{%
  Gary Chartrand and Frank Harary.
  \href{https://www.numdam.org/item/AIHPB_1967__3_4_433_0/}{\emph{Planar permutation graphs}}.
  Ann. Inst. H. Poincar\'e Sect.~B \textbf{3}(4) (1967), 433--438.}
\expandafter\def\csname paper@F26\endcsname{%
  frjnn.
  \href{https://github.com/frjnn/bf-c24/blob/main/PROOF.md}{\emph{C(24): a computer-assisted proof}}.
  GitHub repository \texttt{frjnn/bf-c24} (5 September 2026).}
\expandafter\def\csname paper@F71\endcsname{%
  Delbert R. Fulkerson.
  \href{https://doi.org/10.1007/BF01584085}{\emph{Blocking and anti-blocking pairs of polyhedra}}.
  Math. Programming \textbf{1}(1) (1971), 168--194.}
\expandafter\def\csname paper@GRV26\endcsname{%
  Jan Goedgebeur, Jarne Renders and Steven Van Overberghe.
  \href{https://doi.org/10.1090/mcom/4247}{\emph{Generation of cycle permutation graphs and permutation snarks}}.
  Math. Comp., published online (2026).}
\expandafter\def\csname paper@HZZ18\endcsname{%
  Rong-Xia Hao, Cun-Quan Zhang and Ting Zheng.
  \href{https://doi.org/10.1002/jgt.22184}{\emph{Berge--Fulkerson coloring for $C_{(8)}$-linked graphs}}.
  J.~Graph Theory \textbf{88}(1) (2018), 46--60.}
\expandafter\def\csname paper@LHLZZ26\endcsname{%
  Yilun Luo, Rong-Xia Hao, Rong Luo, Cun-Quan Zhang and Wenjuan Zhou.
  \href{https://doi.org/10.1002/jgt.70097}{\emph{Berge--Fulkerson conjecture, perfect matching partial coverings and odd dividers}}.
  J.~Graph Theory \textbf{114}(1) (2027), 94--109. Published online 14 July 2026.}
\expandafter\def\csname paper@LHZZ21\endcsname{%
  Siyan Liu, Rong-Xia Hao, Cun-Quan Zhang and Zhang Zhang.
  \href{https://doi.org/10.1002/jgt.22720}{\emph{Berge--Fulkerson coloring for $C_{(12)}$-linked permutation graphs}}.
  J.~Graph Theory \textbf{98}(4) (2021), 662--675.}
\expandafter\def\csname paper@MM20\endcsname{%
  Edita M\'a\v{c}ajov\'a and Giuseppe Mazzuoccolo.
  \href{https://doi.org/10.1090/proc/15057}{\emph{Reduction of the Berge--Fulkerson conjecture to cyclically $5$-edge-connected snarks}}.
  Proc. Amer. Math. Soc. \textbf{148}(11) (2020), 4643--4652.}
\expandafter\def\csname paper@U26\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.09123}{\emph{Graph Puzzles IV.7-preview: Removable circuits in cycle permutation graphs and minimal contra pairs}}.
  Hexagon preprint 2612.09123 (2026).}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\red}[1]{\langle #1\rangle}
\newcommand{\sig}{\operatorname{sgn}}

\newcommand{\subhd}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\newcommand{\set}[1]{\{#1\}}
\definecolor{clay}{HTML}{993B21}
\declaretheorem[name=Example,sibling=theorem,style=definition]{example}
\AtBeginDocument{}
\crefname{example}{Example}{Examples}
\crefname{equation}{}{}

\title[Graph Puzzles I.2-preview: Berge--Fulkerson covers]{Graph Puzzles I.2-preview: Berge--Fulkerson covers of cycle permutation graphs}
\author{Nikolay Ulyanov + AI-Slop}
\date{28 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles I.2-preview: Berge–Fulkerson covers of cycle permutation graphs},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
The Berge--Fulkerson conjecture asserts that every bridgeless cubic
graph has six perfect matchings such that each edge lies in exactly
two of them. We prove it for every cycle permutation graph, that is,
every loopless cubic graph whose vertices partition into two induced
circuits called rims. In particular, the conjecture holds for every
permutation snark. When the rims have odd length, we may prescribe
either rim and choose two of the six matchings that together use only
two or four spokes between the rims. These spokes meet the prescribed
rim within at most eight consecutive vertices. Removing the two
matchings from the doubled graph leaves a $4$-regular multigraph.
Its single edges form disjoint even circuits. Its doubled edges form
paths pairing the vertices of these circuits and possibly separate
even circuits. At most four paths have even length. A count modulo two
gives a sufficient condition for a proper $4$-edge-colouring in terms
of the cyclic order of the ends of the even paths. We find two
matchings satisfying this condition by recording each step along one
rim as a signed even displacement along the other.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
Graphs are finite and may have parallel edges. A \emph{circuit} is a
connected $2$-regular subgraph, so two parallel edges form a circuit
of length two. A \emph{Berge--Fulkerson cover} of a cubic graph $G$ is
a list of six perfect matchings of $G$ in which each edge of $G$
occurs exactly twice. A matching may be repeated in the list. The
following conjecture was published by
Fulkerson~\bothcite[-1.2cm]{F71} and is also attributed to Berge.

\begin{conjecturenn}[Berge--Fulkerson conjecture]
Every bridgeless cubic graph has a Berge--Fulkerson cover.
\end{conjecturenn}

Let $2G$ be the multigraph obtained from $G$ by doubling every edge. A
Berge--Fulkerson cover of $G$ is the same as a proper
$6$-edge-colouring of $2G$: the colour classes are the six matchings,
and conversely the two occurrences of an edge may be placed on its two
copies in either order. A cubic graph with a proper $3$-edge-colouring
has a Berge--Fulkerson cover in which each colour class is taken
twice. M\'a\v{c}ajov\'a and Mazzuoccolo~\bothcite[-0.6cm]{MM20} proved that
a counterexample with the fewest vertices is cyclically
$5$-edge-connected and has no proper $3$-edge-colouring.

A \emph{display} of a cubic graph $G$ consists of two disjoint induced
circuits that together cover $V(G)$. These circuits are the
\emph{rims}, and the remaining edges, the \emph{spokes}, form a
perfect matching between the rims. The two rims have the same length.
A loopless cubic graph with a display is a \emph{cycle permutation
graph}. Chartrand and Harary~\bothcite[-0.9cm]{CH67} introduced this
construction for simple graphs. A cycle permutation graph without a proper
$3$-edge-colouring is a \emph{permutation snark}; the Petersen graph
is the smallest one, and Goedgebeur, Renders and Van
Overberghe~\bothcite[-0.4cm]{GRV26} generated all permutation snarks with at
most $46$ vertices. An earlier paper in this series~\bothcite[0.6cm]{U26}
also studies displays with prescribed rims.

\begin{theorem}\label{thm:main}
Every cycle permutation graph has a Berge--Fulkerson cover. In
particular, every permutation snark has one.
\end{theorem}

If the rims have even length, colour the spokes with one colour and
the edges of each rim alternately with two others. The graph is then
$3$-edge-colourable, which gives \Cref{thm:main} for such displays.
For rims of odd length the cover we construct has the following
additional property.

\begin{theorem}\label{thm:spokes}
Let $G$ be a cubic graph with a display whose rims have odd length
$n\ge 3$, and let $U$ be either of the rims. Then $G$ has a
Berge--Fulkerson cover with two entries $P$ and $Q$ of one of the
following forms.
\begin{enumerate}
\item Each of $P$ and $Q$ contains exactly one spoke, and the ends of
these two spokes on $U$ are joined by an arc of $U$ of length $1$,
$3$, $5$ or $7$.
\item For some four consecutive vertices of $U$, the matching $P$
contains exactly one spoke, at the first or at the last of these
vertices, and $Q$ contains exactly the three spokes at the other
three.
\end{enumerate}
\end{theorem}

The arc or the four vertices are found in the course of the proof, and
the cover may depend on the choice of the rim $U$.

The proof has two parts. In the first part
(\Cref{sec:trials,sec:parity}) we choose two perfect matchings $P$
and $Q$ as in \Cref{thm:spokes} and consider the multigraph
$R=2G-P-Q$, which is $4$-regular. A proper $4$-edge-colouring of $R$
completes the cover. The single edges of $R$ form disjoint even
circuits. The doubled edges form paths pairing the vertices of these
circuits and possibly separate even circuits. At most four of the paths
have even length. \Cref{lem:parity} gives a sufficient condition for
a $4$-edge-colouring of $R$ in terms of the cyclic order in which the
ends of the even paths occur on the circuits. Its proof counts
colourings modulo two, and the pairing information along the odd
paths cancels in this count.

The second part (\Cref{sec:steps,sec:three,sec:runs,sec:five,sec:four,sec:double,sec:end})
shows that some choice of $P$ and $Q$ satisfies the condition. Suppose
that every choice fails for the rim $U$. Each step along $U$
corresponds to an odd arc of the other rim $V$, which we record as a
signed even integer. The failure of the choice on two adjacent
vertices of $U$ gives a comparison between two neighbours on $V$, read
in the order of $U$, and the choices on longer arcs give
inequalities between sums of these integers (\Cref{lem:normal}).
Maximal sequences of steps of the same sign then have length one, two
or four, and \Cref{sec:four} excludes length four. In the remaining
pattern, sequences of length one and two alternate around the rim, and
two overlapping arcs of length seven force adjacencies on $V$ that
contradict the comparison required by an arc of length three.

Several earlier results use a circuit that alternates between spokes
and rim edges. Hao, Zhang and Zheng~\bothcite[-1.9cm]{HZZ18} proved the
conjecture for a class of cubic graphs that contains the cycle
permutation graphs with an alternating circuit of length $8$. Liu,
Hao, Zhang and Zhang~\bothcite[-1.0cm]{LHZZ21} treated alternating circuits
of length at most $12$, and Luo, Hao, Luo, Zhang and
Zhou~\bothcite{LHLZZ26} those of length at most $16$.
Computer-assisted proofs cover lengths at most $20$~\bothcite{C20}
and $24$~\bothcite{F26}. For a permutation snark, the latter proof
gives a cover containing both the spoke matching and its symmetric
difference with the edge set of the chosen alternating circuit.
\Cref{thm:main,thm:spokes} have no hypothesis on alternating circuits.
Our proof leaves open whether the six entries can always include
the spoke matching.

\adaptivemeasure
\section{Trials}\label{sec:trials}

From now on $G$ is a cubic graph with a display whose rims $U$ and $V$
have odd length $n\ge 3$. Give the two ends of each spoke the same
label, and fix a direction of each rim; the two directions are chosen
independently. The vertices with label $i$ are $u_i$ on $U$ and $v_i$
on $V$. An \emph{arc} of a rim is a path contained in it, and the
length of a path or of a circuit is its number of edges.

A \emph{trial} consists of a set $K$ of \emph{active} labels and of
\emph{selected} arcs on each rim. The set $K$ is of one of two kinds.
\begin{enumerate}
\item $K$ consists of the labels of the two ends of an arc of $U$ of
length $1$, $3$, $5$ or $7$.
\item $K$ consists of the labels of four consecutive vertices of $U$.
\end{enumerate}
The vertices with a label in $K$ are \emph{active}. On each rim they
cut the circuit into $|K|$ arcs. The selected arcs are every second
one of these, and each selected arc is required to have odd length.
On $U$ the selected arcs are the given arc in (i), and the first and
the third edge of the block of four vertices in (ii). On $V$ either of
the two alternating choices is allowed, provided that its arcs are
odd. In (i) this leaves one choice, since exactly one of the two arcs
of $V$ between the active vertices is odd.

A trial defines a spanning submultigraph $R$ of $2G$. The active
spokes have multiplicity one in $R$ and all other spokes have
multiplicity two. The edges of the unselected arcs have multiplicity
one. Along each selected arc the multiplicities are
\[
                        2,0,2,0,\ldots,2 .
\]
Write $H$, $D$ and $Z$ for the sets of edges of $G$ of multiplicity
one, two and zero in $R$, and also for the subgraphs of $G$ formed by
these edges and their ends. Thus $R=H+2D$. The trial is \emph{even}
if every component of $H$ is a circuit of even length.

\begin{lemma}\label{lem:trial}
For an even trial, $2G-R$ is the sum of two perfect matchings $P$ and
$Q$ of $G$ of the form \textup{(i)} or \textup{(ii)} of
\Cref{thm:spokes}, according to the kind of $K$. The graph $H$ is a
union of disjoint even circuits. Each vertex of $H$ is an end of
exactly one path component of $D$, every other vertex has degree two
in $D$, and every circuit component of $D$ is even. At most four path
components of $D$ have even length.
\end{lemma}

\begin{proof}
At an active vertex the spoke and one rim edge have multiplicity one
and the other rim edge has multiplicity two. At an interior vertex of
an unselected arc both rim edges have multiplicity one and the spoke
has multiplicity two. At an interior vertex of a selected arc one rim
edge has multiplicity zero, the other rim edge has multiplicity two
and so has the spoke. Hence $R$ is $4$-regular, the graph $H$ is a
union of disjoint circuits, and $Z$ is a perfect matching of
$G-V(H)$.

Colour the edges of each circuit of $H$ alternately with two colours,
and let $P$ and $Q$ consist of $Z$ together with the edges of the
first and of the second colour, respectively. These are perfect
matchings of $G$, and $P+Q=H+2Z=2G-R$. Every edge of $Z$ is a rim
edge, so the spokes of $P$ and $Q$ are the active spokes, each in
exactly one of the two matchings. A perfect matching contains an odd
number of spokes, since its rim edges cover the vertices of $U$ in
pairs and $n$ is odd. For $|K|=2$ each of $P$ and $Q$ therefore
contains one active spoke. For $|K|=4$ one of them contains one active
spoke and the other three. In that case let $u_0,u_1,u_2,u_3$ be the
block. The edge $u_1u_2$ lies in $H$ between the spokes at $u_1$ and
$u_2$, so these two spokes have the same colour, and the matching
with one spoke contains the spoke at $u_0$ or at $u_3$.

The vertices of degree one in $D$ are the active vertices, at which
the edge of $D$ is a rim edge, and the interior vertices of unselected
arcs, at which it is a spoke. These are exactly the vertices of $H$.
Every other vertex is incident with one rim edge and one spoke of
$D$. Hence the components of $D$ are paths joining the vertices of
$H$ in pairs and circuits, rim edges and spokes alternate along each
of them, and the circuits are even. A path of even length has a rim
edge at one end and a spoke at the other, so exactly one of its ends
is active. In (i) there are four active vertices. In (ii) the active
vertices on $U$ are joined in pairs by the edges $u_0u_1$ and
$u_2u_3$ of $D$, which are paths of length one, and only the four
active vertices on $V$ can be ends of even paths.
\end{proof}

A proper $4$-edge-colouring of $R$ gives four perfect matchings of
$G$ whose sum is $R$. Together with $P$ and $Q$ they form a
Berge--Fulkerson cover as in \Cref{thm:spokes}. The next section
gives a sufficient condition for such a colouring.
\section{A parity test for four colours}\label{sec:parity}

This section uses only the following structure of $R=H+2D$, which
\Cref{lem:trial} provides for an even trial. The graph $H$ is a union
of disjoint even circuits. The path components of $D$ join the
vertices of $H$ in pairs and their interior vertices lie outside
$H$. The remaining components of $D$ are even circuits disjoint from
$H$.

Give each path component of $D$ of even length its own letter, and
\emph{mark} its two ends with that letter. Let $h$ be the number of
letters. Reading the marks around each circuit of $H$ gives a cyclic
word, possibly empty. A \emph{gap} is an arc of a circuit of $H$
between two marks that are consecutive on the circuit; a circuit with
exactly one mark is itself a gap, from the mark to itself. When every
circuit of $H$ carries a mark, let $T$ be the multigraph on the
letters with one edge for each gap, joining the letters at its two
ends. A circuit with one mark gives a loop of $T$. Every letter has
degree four in $T$.

\begin{lemma}\label{lem:parity}
The multigraph $R$ has a proper $4$-edge-colouring if one of the
following conditions holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $h=0$.
\item $h=2$, every circuit of $H$ carries a mark, and $T$ has no
loop.
\item $h=4$, every circuit of $H$ carries a mark, $T$ has no loop,
and some two letters are joined by an odd number of edges of $T$.
\end{enumerate}
\end{lemma}

\begin{proof}
The colours are $0,1,2,3$. In a proper $4$-edge-colouring of $R$ the
two copies of an edge of $D$ carry a set of two colours, and at a
vertex of degree two in $D$ the two sets are complementary. Along a
path component of $D$ the sets therefore alternate between a set and
its complement, and at each end of the path the two edges of $H$
carry the complement of the set on the last edge of the path. Hence
the edges of $H$ satisfy two conditions. At the two ends of a path of
odd length, the two edges of $H$ at one end carry the same set of two
colours as the two edges at the other end. At the two ends of a path
of even length the four edges of $H$ carry four distinct colours.
Conversely, a colouring of $E(H)$ with these two properties extends
to a proper $4$-edge-colouring of $R$: on each path start with the
complementary set at one end and alternate, and on each circuit
component of $D$, which is even, alternate $\set{0,1}$ and
$\set{2,3}$. We call the two properties the \emph{odd condition} and
the \emph{even condition}.

If $h=0$, colour the edges of each circuit of $H$ alternately $0$ and
$1$. The odd condition holds at every path, which proves (a).

\subhd{Terminals}
Assume from now on that $h\in\set{2,4}$ and that every circuit of $H$
carries a mark. A \emph{terminal} is a pair consisting of a marked
vertex and an edge of $H$ at that vertex. There are $4h$ terminals,
four for each letter, and they form the \emph{group} of that letter.
An edge of $H$ joining two marked vertices gives two terminals. Fix
an order of the four terminals in each group. A \emph{word} assigns a
colour to every terminal. For a word $w$ let $N(w)$ be the number of
colourings of $E(H)$ that take the values of $w$ at the terminals and
satisfy the odd condition at every path of odd length. The even
condition is not imposed. If $w$ has four distinct colours in each
group and $N(w)>0$, then a colouring counted by $N(w)$ satisfies both
conditions. It therefore suffices to find such a word with $N(w)$
odd.

\subhd{Pairings}
A \emph{pairing} is a partition of the set of terminals into pairs.
For a pairing $J$ and a word $w$ put $p_J(w)=1$ if $w$ is constant on
every pair of $J$, and $p_J(w)=0$ otherwise. We claim that there are
$c_J\in\F$, independent of $w$, such that
\begin{equation}\label{eq:expansion}
        N(w)\equiv\sum_J c_J\,p_J(w)\pmod 2\qquad\text{for every word }w .
\end{equation}
Consider a path of odd length, let $x_1,x_2$ be the colours of the two
edges of $H$ at one of its ends and $y_1,y_2$ those at the other end.
The odd condition at this path holds exactly when the number of true
statements among
\[
        x_1=y_1\ \text{and}\ x_2=y_2,\qquad\qquad
        x_1=y_2\ \text{and}\ x_2=y_1
\]
is odd. Indeed, both are true only if the four colours are equal, and
exactly one is true when the two sets are equal and have two elements.
A \emph{choice} $s$ selects one of the two statements for every path
of odd length, and $N(w)$ is congruent modulo two to the sum over all
choices $s$ of the number $N_s(w)$ of colourings of $E(H)$ that agree
with $w$ at the terminals and satisfy every selected statement. For a
fixed $s$ form a graph on the pairs $(x,e)$ with $x\in V(H)$ and $e$
an edge of $H$ at $x$: join the two pairs of each edge $e$, and join
the pairs that a selected statement requires to have equal colours.
A terminal has degree one in this graph and every other vertex has
degree two. The components are therefore circuits and paths, and the
paths join the terminals in pairs. The colourings counted by
$N_s(w)$ are the functions constant on the components and equal to
$w$ at the terminals. If some component is a circuit, their number is
divisible by four. Otherwise it is $p_J(w)$, where $J$ is the pairing
given by the paths. This proves \eqref{eq:expansion}.

By \eqref{eq:expansion}, if two sets $\mathcal W$ and $\mathcal W'$ of
words satisfy
$\sum_{w\in\mathcal W}p_J(w)\equiv\sum_{w\in\mathcal W'}p_J(w)$ modulo
two for every pairing $J$, then
\begin{equation}\label{eq:transfer}
        \sum_{w\in\mathcal W}N(w)\equiv\sum_{w\in\mathcal W'}N(w)\pmod 2 .
\end{equation}

\subhd{Binary words}
A word or a colouring is \emph{binary} if its values lie in
$\set{0,1}$. Let $w$ be a binary word. Exchanging the colours $2$ and
$3$ is an involution on the colourings counted by $N(w)$, and its
fixed points are the binary ones. A binary colouring satisfies the odd
condition at a path exactly when the two edges of $H$ at each end of
the path have different colours. Since every circuit of $H$ carries a
mark, every edge of $H$ lies in exactly one gap, and the binary
colourings counted by $N(w)$ are those that alternate along every
gap. Let $J_0$ be the pairing that pairs the two terminals at the
ends of each gap, and for such a pair $\set{s,t}$ let $\delta_{st}$
be the number of interior vertices of the gap, reduced modulo two. A
gap that is a single edge has $\delta_{st}=0$. An alternating
colouring of a gap is determined by its value at $s$, and it has the
value $w_t$ at $t$ exactly when $w_s+w_t\equiv\delta_{st}$. Hence, for
a binary word $w$,
\begin{equation}\label{eq:gap}
 N(w)\equiv 1\pmod 2\quad\Longleftrightarrow\quad
 w_s+w_t\equiv\delta_{st}\pmod 2\ \text{ for every }\set{s,t}\in J_0 .
\end{equation}
For a pairing $J$ and two groups $X\ne Y$ let $m_{XY}(J)$ be the
number of pairs of $J$ with one terminal in $X$ and the other in $Y$.
A pair of $J$ inside one group is a \emph{loop} of $J$. The numbers
$m_{XY}(J_0)$ are the multiplicities of the edges of $T$, and the
loops of $J_0$ are the loops of $T$.

\subhd{Two letters}
Let $h=2$ and call the groups $A$ and $B$. Let $\mathcal W$ be the set
of words that have the colours $0,1,2,3$ in this order on $A$ and
four distinct colours on $B$, and let $\mathcal W'$ be the set of
binary words that vanish on $A$. Let $J$ be a pairing. It has as many
loops in $A$ as in $B$. If $J$ has no loop, exactly one word of
$\mathcal W$ and exactly one word of $\mathcal W'$ is constant on its
pairs. If $J$ has $k\ge 1$ loops in $B$, no word of $\mathcal W$ is
constant on its pairs, and $2^k$ words of $\mathcal W'$ are. The
hypothesis of \eqref{eq:transfer} therefore holds. In (b) the pairing
$J_0$ has no loop, so each terminal of $B$ is paired with a terminal
of $A$, and exactly one word of $\mathcal W'$ satisfies the right
side of \eqref{eq:gap}. By \eqref{eq:gap} and \eqref{eq:transfer} the
sum of $N(w)$ over $\mathcal W$ is odd. Some word of $\mathcal W$ thus
has $N(w)$ odd, and it has four distinct colours in each group. This
proves (b).

\subhd{Four letters}
Let $h=4$. For a pairing $J$ without loops, each group meets four
pairs, and comparing these four sums gives $m_{XY}(J)=m_{X'Y'}(J)$
whenever $\set{X,Y}$ and $\set{X',Y'}$ are complementary pairs of
groups. In (c) the pairing $J_0$ has no loop and one of the numbers
$m_{XY}(J_0)$ is odd. The three values on the three divisions of the
groups into two pairs sum to four, so exactly two of them are odd, and
one of them equals $1$. Name the groups $A$, $B$, $C$, $E$ so that
$m_{AC}(J_0)=1$. For a pairing $J$ without loops write
\[
  a=m_{AB}=m_{CE},\qquad b=m_{AC}=m_{BE},\qquad
  c=m_{AE}=m_{BC},\qquad a+b+c=4 ,
\]
and put $f(J)=1$ if $b=1$, or if $b=0$ and $a$ is odd. Put $f(J)=0$
in all other cases, and for every pairing with a loop. Then
$f(J_0)=1$.

Let $\mathcal W$ be the set of words that have four distinct colours
in each group, the colours $0,1,2,3$ in this order on $A$, and an
even permutation of $0,1,2,3$ on $C$. We claim that
\begin{equation}\label{eq:rain}
        \sum_{w\in\mathcal W}p_J(w)\equiv f(J)\pmod 2
        \qquad\text{for every pairing }J .
\end{equation}
No word of $\mathcal W$ is constant on a loop, so let $J$ have no
loop. In a word of $\mathcal W$ that is constant on the pairs of $J$,
each colour occupies one terminal of each group, hence two pairs of
$J$ on complementary pairs of groups. The colours on the pairs
between $A$ and the other groups are prescribed. They determine the
set of colours on the $a$ pairs between $C$ and $E$, on the $b$ pairs
between $B$ and $E$ and on the $c$ pairs between $B$ and $C$, and
these sets can be distributed in $a!\,b!\,c!$ ways. It remains to
count the distributions that give an even permutation on $C$. If
$b\ge 2$, exchanging the colours of two fixed pairs between $B$ and
$E$ does not change the permutation on $C$, so this number is even.
If $b\le 1$, then $a\ge 2$ or $c\ge 2$. Fix two pairs between
$C$ and $E$ in the first case, or between $B$ and $C$ in the second.
Exchanging their colours reverses the parity of the permutation on $C$.
The number is then $a!\,c!/2$. For $b=1$ and $a=0,1,2,3$ it equals
$3,1,1,3$. For $b=0$ and $a=0,\ldots,4$ it equals $12,3,2,3,12$. This
proves \eqref{eq:rain}.

Write $A_1,\ldots,A_4$ for the values of a word on the terminals of
$A$ in their fixed order, and similarly for the other groups. Let
$\mathcal W'$ be the set of binary words that satisfy the eight
equations
\begin{equation}\label{eq:eight}
\begin{aligned}
 A_i+A_4&=1,\qquad C_i+C_4=1 &&(1\le i\le 3),\\
 B_1+B_2+B_3+B_4&=1,\qquad E_4=1
\end{aligned}
\end{equation}
over $\F$. We claim that, for every pairing $J$ and every choice of
$\varepsilon_{st}\in\F$ for the pairs $\set{s,t}$ of $J$,
\begin{equation}\label{eq:bin}
   \bigl|\set{w\in\mathcal W' : w_s+w_t=\varepsilon_{st}
   \text{ for every }\set{s,t}\in J}\bigr|\equiv f(J)\pmod 2 .
\end{equation}
A binary word with the prescribed sums is given by one variable for
each pair of $J$. The equations \eqref{eq:eight} then form a system of
eight affine equations in eight variables over $\F$. The number of its
solutions is odd exactly when the homogeneous system has only the
zero solution. In the homogeneous system each pair carries one value,
the two terminals of a pair take this value, and the right sides of
\eqref{eq:eight} are zero.

Suppose that $J$ has a loop. If the loop lies in $A$ or in $C$, two of
the three equations of that group coincide or one of them is void,
and seven equations in eight variables have a nonzero solution. If
the loop lies in $B$, or in $E$ and avoids the fourth terminal of
$E$, its variable occurs in no equation. If the loop contains the
fourth terminal of $E$, the value $0$ on this loop and $1$ on all
other pairs is a nonzero solution. In each case the number in
\eqref{eq:bin} is even.

Suppose that $J$ has no loop. In a solution of the homogeneous system
all pairs at $A$ have a common value $\alpha$ and all pairs at $C$ a
common value $\gamma$. If $b\ge 1$, a pair between $A$ and $C$ gives
$\alpha=\gamma$. The $b$ pairs between $B$ and $E$ have further
values, and two equations remain. For $b\ge 2$ these are two
equations in at least three unknowns, and there is a nonzero
solution. For $b=1$ the equation at $B$ reads $3\alpha+\beta=0$,
where $\beta$ is the value of the pair between $B$ and $E$, and the
equation $E_4=0$ then gives $\alpha=0$. Only the zero solution
remains. If $b=0$, the equation at $B$ reads $a\alpha+c\gamma=0$,
which is $a(\alpha+\gamma)=0$ because $a+c=4$, and the equation
$E_4=0$ says that one of $\alpha$ and $\gamma$ is zero. Only the zero
solution remains exactly when $a$ is odd. This proves \eqref{eq:bin}.

By \eqref{eq:rain} and \eqref{eq:bin} with all
$\varepsilon_{st}=0$, the sets $\mathcal W$ and $\mathcal W'$ satisfy
the hypothesis of \eqref{eq:transfer}. By \eqref{eq:gap}, the sum of
$N(w)$ over $\mathcal W'$ is congruent to the number in
\eqref{eq:bin} for $J=J_0$ and $\varepsilon=\delta$, hence to
$f(J_0)=1$. The sum of $N(w)$ over $\mathcal W$ is therefore odd, and
some word of $\mathcal W$ has $N(w)$ odd. This proves (c).
\end{proof}

In (b) and (c) the condition is on the cyclic words alone. A trial is
\emph{good} if it is even and its multigraph $R$ satisfies (a), (b)
or (c). By
\Cref{lem:trial} and the remark after it, a good trial gives a cover
as in \Cref{thm:spokes}.

\begin{example}\label{ex:trial}
Let $n=9$, let $U$ carry the labels in the order $0,1,\ldots,8$, and
let $V$ carry them in the order $0,4,5,3,7,2,8,1,6$
(Figure~\hyperlink{gp:fig:example}{1}). Take $K=\set{0,3}$. The
selected arcs are $u_0u_1u_2u_3$ and $v_0v_4v_5v_3$. The paths of $D$
of even length are
\[
  u_0u_1v_1,\qquad v_0v_4u_4,\qquad u_3u_2v_2,\qquad v_3v_5u_5 ,
\]
with the letters $A$, $B$, $C$, $E$ in this order, and the paths of
odd length are the spokes with labels $6$, $7$ and $8$. The graph $H$
is one circuit of length $14$. Read from $u_0$ along the spoke
$u_0v_0$, its word is $ABACECBE$. Thus $T$ has no loop and $A$ and
$C$ are joined by one edge, so \Cref{lem:parity}(c) applies. The
colours
\[
            1,3,2,3,0,3,2,1,2,0,3,2,3,0
\]
on the edges of the circuit in the same order extend to a proper
$4$-edge-colouring of $R$. The four edges of $H$ at the two ends of
each even path have four distinct colours. At both ends of the spokes
$6$, $7$ and $8$ the two edges of $H$ carry the sets $\set{2,3}$,
$\set{2,3}$ and $\set{0,3}$, respectively.
\end{example}

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:example}{}%
\centering
\begin{tikzpicture}[x=1.33cm,y=1cm,
  vertex/.style={draw,circle,fill=white,inner sep=0pt,minimum size=14pt,
                 font=\small},
  link/.style={draw=black,line width=.6pt,double=white,double distance=1.5pt},
  single/.style={black,line width=.8pt},
  zero/.style={gray,densely dotted,line width=.85pt},
  tag/.style={font=\small\bfseries,text=clay}]
  \foreach \i in {0,...,8} \coordinate (u\i) at (\i,1.05);
  \foreach \i [count=\j from 0] in {0,4,5,3,7,2,8,1,6}
     \coordinate (v\i) at (\j,-1.05);
  \foreach \t/\side in {u/1,v/-1}{
    \draw[single,rounded corners=5pt]
       (0,\side*1.05)--(-.36,\side*1.05)--(-.36,\side*1.89)
       --(8.36,\side*1.89)--(8.36,\side*1.05)--(8,\side*1.05);
    \draw[link] (0,\side*1.05)--(1,\side*1.05);
    \draw[zero] (1,\side*1.05)--(2,\side*1.05);
    \draw[link] (2,\side*1.05)--(3,\side*1.05);
    \draw[single] (3,\side*1.05)--(8,\side*1.05);
  }
  \foreach \i in {1,2,4,5,6,7,8}
       \draw[link,preaction={draw=white,line width=5.1pt,double=none}]
         (u\i)--(v\i);
  \foreach \i in {0,3}
       \draw[single,preaction={draw=white,line width=3pt}] (u\i)--(v\i);
  \foreach \i in {0,...,8}{
    \node[vertex] at (u\i) {\i};
    \node[vertex] at (v\i) {\i};
  }
  \node at (-.73,1.05) {$U$};
  \node at (-.73,-1.05) {$V$};
  \foreach \i/\a in {0/A,3/C,4/B,5/E}
    \node[tag,above=7pt] at (u\i) {\a};
  \foreach \i/\a in {1/A,0/B,2/C,3/E}
    \node[tag,below=7pt] at (v\i) {\a};
\end{tikzpicture}
\caption{The trial of \Cref{ex:trial}. Single lines are the edges of
$H$, double lines the edges of $D$, and dotted lines the edges of
$Z$. Equal numbers mark the two ends of a spoke.}
\end{figure}
\endgroup
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:example}{}\fi

\section{Steps on the two rims}\label{sec:steps}

Consider a trial of kind (i). The unselected arcs of $U$ and of $V$
have even length, because the selected arcs are odd and $n$ is odd.
Together with the two active spokes they form a circuit, so $H$ is
one even circuit and the trial is even. A path of $D$ that joins two
active vertices is odd, and every even path has exactly one active
end, so $h\in\set{0,2,4}$. The marks form one cyclic word, and the
edges of $T$ correspond to the pairs of consecutive letters of this
word. We call a cyclic word \emph{good} if no two consecutive letters
of it are equal and, when it has four distinct letters, some two letters are
consecutive in it an odd number of times. By \Cref{lem:parity}, a
trial of kind (i) is good if $h=0$, or if $h\in\set{2,4}$ and its
word is good.

\emph{From now on we assume that no trial is good.} All statements of
\Cref{sec:steps,sec:three,sec:runs,sec:five,sec:four,sec:double,sec:end}
are made under this assumption, and \Cref{sec:end} ends with a
contradiction.

\subhd{Blocks}
Choose a vertex of $U$ and one of the two directions of $U$, and give
the labels the numbers $0,1,\ldots,n-1$ in the order in which they
occur on $U$ from this vertex in this direction. Numbers are read
modulo $n$. Every statement below holds for each such numbering, and
several numberings will be used in one argument: a statement
\emph{at the labels} $s,\ldots,s+\ell$ is the statement with $s$ in
the role of $0$. For $1\le\ell<n$ the \emph{block} $0,\ldots,\ell$
consists of the labels with these numbers. The other labels form its
\emph{exterior}, and for two exterior labels we write $a\prec b$ if
$a<b$, that is, if $a$ occurs before $b$ on the way from $\ell$ to
$0$ through the exterior. A block $i,\ldots,j$ with $0\le i<j\le\ell$
has a larger exterior, in which the labels exterior to
$0,\ldots,\ell$ occur in the same order. A comparison between two
such labels may therefore be made in either block.

The label that follows $i$ on $V$, in the fixed direction of $V$, is
$i^+$, and the label that precedes it is $i^-$. A sign $s$ in a
superscript selects one of the two, so that $i^{s}$ is $i^+$ for
$s=+$. A \emph{contact} $ij$ is a pair of labels such that $v_iv_j$
is an edge of $V$. For $0\le i<j\le n-1$ its \emph{distance} is
$j-i$.

\subhd{Displacements}
For distinct labels $i$ and $j$ let $p$ be the number of edges of $V$
from $v_i$ to $v_j$ in the direction of $V$, and put
\[
   [i,j]=n-p\ \text{ if $p$ is odd},\qquad
   [i,j]=-p\ \text{ if $p$ is even}.
\]
Thus $[i,j]$ is a nonzero even integer in $(-n,n)$, and
$[j,i]=-[i,j]$. The even arc of $V$ between $v_i$ and $v_j$ has
length $|[i,j]|$. The odd arc has length $n-|[i,j]|$, and it leaves
$v_i$ in the direction of $V$ if $[i,j]>0$ and against it if
$[i,j]<0$. The \emph{steps} are the numbers
\[
             x_i=[i,i+1],\qquad i\in\mathbb Z/n\mathbb Z .
\]
For an even integer $z$ that is not divisible by $n$ let $\red z$ be
the integer in $(-n,n)$ congruent to $z$ modulo $2n$. Since
$[i,j]\equiv-p$ modulo $n$, we have $[i,j]+[j,k]\equiv[i,k]$ modulo
$n$ for distinct labels $i,j,k$, and hence modulo $2n$, because both
sides are even and $n$ is odd. Therefore
\begin{equation}\label{eq:telescope}
        [i,j]=\red{x_i+\dots+x_{j-1}}\qquad(i<j<i+n).
\end{equation}
In particular the sum $S=x_i+\dots+x_{j-1}$ is not divisible by $n$.
Contacts are read off from this sum:
\begin{equation}\label{eq:contact}
   i^+=j\ \Longleftrightarrow\ S\equiv n-1\pmod{2n},\qquad
   i^-=j\ \Longleftrightarrow\ S\equiv n+1\pmod{2n}.
\end{equation}
Reversing the direction of $V$ negates all displacements and
exchanges $i^+$ with $i^-$. Numbering $U$ in the opposite direction,
so that the label $i$ of a block $0,\ldots,\ell$ receives the number
$\ell-i$, and reversing $V$ as well turns the list of steps
$x_0,\ldots,x_{\ell-1}$ into $x_{\ell-1},\ldots,x_0$. It exchanges
$i^+$ with $i^-$ and reverses the order $\prec$ on the exterior of
the block. We call this second operation \emph{reversal}. The set of
trials does not depend on the directions of the rims, so our
assumption is preserved by both operations.

\subhd{The adjacent test}

\begin{lemma}\label{lem:adj}
Every step satisfies $2\le|x_i|\le n-3$, so $n\ge 5$. For
$s=\sig x_i$,
\begin{equation}\label{eq:adj}
                   (i+1)^{-s}\prec i^{s}
\end{equation}
in the exterior of the block $i,i+1$.
\end{lemma}

\begin{proof}
Consider the trial on $i$ and $i+1$. Its selected arc on $V$ is the
odd arc between $v_i$ and $v_{i+1}$, which leaves $v_i$ in the
direction $s$. If $|x_i|=n-1$, this arc is the edge $v_iv_{i+1}$. The
components of $D$ at the four active vertices are then the edges
$u_iu_{i+1}$ and $v_iv_{i+1}$, so $h=0$ and the trial is good. Hence
$|x_i|\le n-3$ and the selected arc has length at least three. Its
first and last edges lie in $D$ and join $v_i$ to $v_j$ with
$j=i^{s}$, and $v_{i+1}$ to $v_k$ with $k=(i+1)^{-s}$. The vertices
$v_j$ and $v_k$ are distinct interior vertices of the arc, so $u_j$
and $u_k$ lie on $H$. The components of $D$ at $v_i$ and $v_{i+1}$ are
therefore the paths $v_iv_ju_j$ and $v_{i+1}v_ku_k$ of length two,
with letters $A$ and $B$, say, and the component at $u_i$ is the edge
$u_iu_{i+1}$. Read from $u_i$ across the spoke, the circuit $H$
passes $v_i$, then $v_{i+1}$, and then the exterior of the block in
the order $\prec$. If $j\prec k$, its word is $ABAB$, which is good.
Hence $k\prec j$.
\end{proof}

\subhd{Trials on longer arcs}
Let $\ell\in\set{3,5,7}$ with $\ell<n$, and consider the trial on $0$
and $\ell$. Put
\[
          \alpha=x_0,\qquad \rho=[1,\ell-1],\qquad \beta=x_{\ell-1},\qquad
          \tau=[0,\ell]=\red{\alpha+\rho+\beta},
\]
and $\sigma=\sig\tau$. The selected arc of $V$ leaves $v_0$ in the
direction $\sigma$ and has length $n-|\tau|$. The edges of $D$ on $V$
are the first, the third, and every further odd-numbered edge of this
arc. We read $H$ from $u_0$ across the spoke to $v_0$, along the
unselected arc of $V$ to $v_\ell$, across the spoke to $u_\ell$, and
through the exterior of the block in the order $\prec$. The active
vertices are named
\[
            X=u_0,\qquad A=v_0,\qquad B=v_\ell,\qquad Y=u_\ell
\]
in the order of this reading. When the component of $D$ at one of
them is an even path, the same letter denotes the path, and the other
end of the path is the \emph{second mark} of the letter. A second
mark on $V$ is \emph{fixed}, and a second mark on $U$ is
\emph{exterior}. For two letters with exterior second marks we write
$X\prec A$, for instance, if the label of the second mark of $X$
precedes that of $A$.

The trial on $0$ and $\ell$ is \emph{clean} if no edge of $D$ on $V$
joins one of $v_0,v_1,v_{\ell-1},v_\ell$ to a vertex $v_j$ with
$0\le j\le\ell$.

\begin{lemma}\label{lem:marks}
In a clean trial on $0$ and $\ell$ the four paths $X$, $A$, $B$, $Y$
are even. The second marks of $A$ and $B$ are exterior, with the
labels $0^{\sigma}$ and $\ell^{-\sigma}$. The second mark of $X$ is
$v_1$ if $v_1$ lies on the unselected arc of $V$; otherwise it is
exterior with the label $1^{-\sig\alpha}$. The second mark of $Y$ is
$v_{\ell-1}$ if $v_{\ell-1}$ lies on the unselected arc of $V$;
otherwise it is exterior with the label $(\ell-1)^{\sig\beta}$.
\end{lemma}

\begin{proof}
The path at $v_0$ starts with the first edge of the selected arc,
which leads to $v_j$ with $j=0^{\sigma}$. The label $j$ is exterior
because the trial is clean. Hence $v_j$ is an interior vertex of the
selected arc, $u_j$ lies on $H$, and the path is $v_0v_ju_j$. The same
holds at $v_\ell$ with $j=\ell^{-\sigma}$.

The path at $u_0$ starts $u_0u_1v_1$, since the label $1$ is not
active. If $v_1$ lies on the unselected arc, the path ends there.
Otherwise $v_1$ is an interior vertex of the selected arc, at
distance $d$ from $v_0$ along it, and the edge of $D$ at $v_1$ is the
edge number $d$ of the arc if $d$ is odd and the edge number $d+1$ if
$d$ is even. In the first case the part of the arc from $v_0$ to
$v_1$ is odd, so $\sigma=\sig\alpha$ and the edge leaves $v_1$
against $\sigma$. In the second case $\sigma=-\sig\alpha$ and the
edge leaves $v_1$ in the direction $\sigma$. In both cases it leads
to $v_j$ with $j=1^{-\sig\alpha}$. This label is exterior because the
trial is clean, and the path is $u_0u_1v_1v_ju_j$. The statement for
$Y$ follows by reversal.
\end{proof}

The proof shows more. In every trial on $0$ and $\ell$ the edges of
$D$ at $v_0$ and $v_\ell$ lead to the labels $0^{\sigma}$ and
$\ell^{-\sigma}$. An edge of $D$ on $V$ at $v_1$ or at
$v_{\ell-1}$ exists only if the vertex lies on the selected arc, and
it leads to the label $1^{-\sig\alpha}$ or
$(\ell-1)^{\sig\beta}$. In particular, the trial is clean if none
of these four labels belongs to the block.

\begin{lemma}\label{lem:words}
Consider a trial on $0$ and $\ell$ in which the paths $X$, $A$, $B$,
$Y$ are even and the second marks of $A$ and $B$ are exterior.
\begin{enumerate}
\item The second marks of $X$ and $Y$ are not both fixed.
\item If the second mark of $Y$ is fixed and that of $X$ is
exterior, then $A\prec X$. If the second mark of $X$ is fixed and
that of $Y$ is exterior, then $Y\prec B$.
\item If all four second marks are exterior, $X\prec A$ and
$B\prec Y$, then
\begin{equation}\label{eq:forced}
                   X\prec A\prec B\prec Y .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The word of $H$ consists of $X$, $A$, the fixed second marks in their
order on the unselected arc of $V$, then $B$, $Y$, and the exterior
second marks in the order $\prec$. If both second marks are fixed,
it is one of
\[
  XAXYBY\,AB,\qquad XAXYBY\,BA,\qquad XAYXBY\,AB,\qquad XAYXBY\,BA .
\]
If only that of $Y$ is fixed and $X\prec A$, it is one of
\[
  XAYBY\,XAB,\qquad XAYBY\,XBA,\qquad XAYBY\,BXA .
\]
If all are exterior, $X\prec A$, $B\prec Y$ and \eqref{eq:forced}
fails, it is one of
\[
  XABY\,XBAY,\quad XABY\,XBYA,\quad XABY\,BXAY,\quad
  XABY\,BXYA,\quad XABY\,BYXA .
\]
In none of these twelve cyclic words are two consecutive letters
equal. The letters $X$ and $Y$ are consecutive exactly once in each
word of the first list, $A$ and $Y$ exactly once in each word of the
second list, and $A$ and $Y$ in the first four words and $A$ and $B$
in the last word of the third list. All twelve words are good, which
proves (i), the first part of (ii), and (iii). The second part of
(ii) follows by reversal, which exchanges $X$ with $Y$ and $A$ with
$B$ and reverses $\prec$.
\end{proof}

\begin{example}\label{ex:opposite}
Let $n=9$, and let $V$ carry the labels in the order
$0,4,1,5,3,6,7,2,8$. The first three steps are $-2,4,-6$. The trial
on $2$ and $3$ has the selected arc $v_2v_7v_6v_3$, and
\eqref{eq:adj} reads $6\prec 7$. The trial on $0$ and $3$ has
$\tau=-4$ and the selected arc $v_0v_8v_2v_7v_6v_3$. It is clean, the
second mark of $X$ is $v_1$, and the second marks of $A$, $B$, $Y$
are exterior with the labels $8$, $6$, $7$. By
\Cref{lem:words}(ii) this trial requires $7\prec 6$. Hence one of the
two trials is good, in whichever order the labels $4,\ldots,8$ lie on
$U$.
\end{example}

\begin{lemma}\label{lem:normal}
Let the trial on $0$ and $\ell$ be clean, and let $\rho>0$. Then
\begin{equation}\label{eq:rules}
\begin{array}{ll}
 \rho+\max(\alpha,\beta)>n&\text{if }\alpha>0\text{ and }\beta>0,\\[2pt]
 \alpha+\rho<n&\text{if }\alpha>0>\beta,\\[2pt]
 \rho+\beta<n&\text{if }\alpha<0<\beta,\\[2pt]
 \rho>\max(-\alpha,-\beta)&\text{if }\alpha<0\text{ and }\beta<0.
\end{array}
\end{equation}
For $\rho<0$ the same inequalities hold for
$-\alpha,-\rho,-\beta$.
\end{lemma}

\begin{proof}
The last sentence follows by reversing $V$, and the third line
follows from the second by reversal. We first compare $\tau$ with
$\alpha$ and $\beta$. Let $\tau>0$. The selected arc leaves $v_0$ in
the direction of $V$ and has length $n-\tau$, and $v_1$ is reached
from $v_0$ after $n-\alpha$ edges if $\alpha>0$ and after $-\alpha$
edges if $\alpha<0$. By \Cref{lem:marks} the second mark of $X$ is
exterior exactly when $\tau<\alpha$ in the first case and when
$\tau<n+\alpha$ in the second. The same holds for $Y$ and $\beta$. If
$\alpha>0$ and the second mark of $X$ is exterior, then $X\prec A$:
the two labels are $1^-$ and $0^+$, and \eqref{eq:adj} applies at the
labels $0,1$. Similarly, if $\beta>0$ and the second mark of $Y$ is
exterior, then $B\prec Y$. \Cref{lem:words}(i) and (ii) now give, for
$\tau>0$,
\begin{equation}\label{eq:tau}
 \begin{array}{rcl}
 \alpha>0,\ \beta>0&\ \Longrightarrow\ &\tau<\min(\alpha,\beta),\\
 \alpha>0>\beta&\ \Longrightarrow\ &\tau<n+\beta,\\
 \alpha<0<\beta&\ \Longrightarrow\ &\tau<n+\alpha,\\
 \alpha<0,\ \beta<0&\ \Longrightarrow\ &\tau<n+\max(\alpha,\beta).
 \end{array}
\end{equation}
In the first line, for instance, a fixed second mark of $X$ together
with an exterior one of $Y$ gives $B\prec Y$, against
\Cref{lem:words}(ii). For $\tau<0$ the implications \eqref{eq:tau}
hold for $-\alpha,-\beta,-\tau$.

Now let $\rho>0$ and $S=\alpha+\rho+\beta$. Let $\alpha,\beta>0$ and
suppose that $\rho+\max(\alpha,\beta)<n$. Then $0<S<2n$. If $S<n$,
then $\tau=S>\min(\alpha,\beta)$. If $S>n$, then
$-\tau=2n-S>n-\min(\alpha,\beta)$. Both contradict \eqref{eq:tau}.
Let $\alpha>0>\beta$ and suppose that $\alpha+\rho>n$. Then
$0<S<2n$. If $S<n$, then $\tau=S>n+\beta$, and if $S>n$, then
$-\tau=2n-S>n-\alpha$, again a contradiction. Let $\alpha,\beta<0$
and suppose that $\rho<\max(-\alpha,-\beta)$. Then $-2n<S<0$. If
$S>-n$, then $-\tau=-S>\min(-\alpha,-\beta)$, and if $S<-n$, then
$\tau=2n+S>n+\max(\alpha,\beta)$. Equality in \eqref{eq:rules} does
not occur: in the first three lines one side is even and the other
odd, and $\rho=-\alpha$ or $\rho=-\beta$ would place $v_{\ell-1}$ at
$v_0$ or $v_1$ at $v_\ell$.
\end{proof}

\begin{lemma}\label{lem:first}
In a clean trial on $0$ and $\ell$ with $\sig\tau=\sig\alpha$, the
second mark of $B$ is not the first of the exterior second marks in
the order $\prec$.
\end{lemma}

\begin{proof}
As in the preceding proof, $X\prec A$ whenever the second mark of $X$
is exterior. If the second mark of $B$ were the first exterior one,
we would also have $B\prec Y$ whenever the second mark of $Y$ is
exterior. Each of the four combinations of fixed and exterior second
marks of $X$ and $Y$ then contradicts \Cref{lem:words}.
\end{proof}

\begin{lemma}\label{lem:direct}
\begin{enumerate}
\item Let $\ell\in\set{3,5,7}$, $\ell<n$, and let $0\ell$ be a
contact. Then $v_1$ precedes $v_{\ell-1}$ on the arc of $V$ from
$v_0$ to $v_\ell$ of length $n-1$.
\item Let $2\le\ell<n$. If $0^{s}=\ell$ for $s=\sig x_0$, then
$1^{-s}\in\set{2,\ldots,\ell-1}$. If $\ell^{-s}=0$ for
$s=\sig x_{\ell-1}$, then $(\ell-1)^{s}\in\set{1,\ldots,\ell-2}$. In
particular $\ell\ge 3$ in both cases.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The selected arc of the trial on $0$ and $\ell$ is the edge
$v_0v_\ell$, which is a component of $D$. The other two components at
active vertices are the paths $u_0u_1v_1$ and
$u_\ell u_{\ell-1}v_{\ell-1}$. If $v_{\ell-1}$ preceded $v_1$ on the
unselected arc, the word would be $XYXY$, which is good.

(ii) By \eqref{eq:adj} at the labels $0,1$ we have
$1^{-s}\prec 0^{s}=\ell$ in the exterior of the block $0,1$, which is
read $2,3,\ldots,n-1$. The second statement follows by reversal.
\end{proof}
\section{Three consecutive steps}\label{sec:three}

Lists of steps are written with letters for their absolute values:
the steps $a,b,-c$ are $x_0=a$, $x_1=b$ and $x_2=-c$ with positive
$a$, $b$, $c$. A \emph{pair} consists of two consecutive steps of the
same sign. It is \emph{small} if the sum of the two absolute values
is less than $n$, and \emph{large} if this sum exceeds $n$. The sum
is even, so it is different from $n$.

\Needspace{9\baselineskip}
We need one trial of kind (ii).

\begin{lemma}\label{lem:quad}
Suppose that $v_0,v_1,v_2,v_3$ cut $V$ into an even arc between $v_0$
and $v_3$, an odd arc between $v_1$ and $v_2$, and two odd arcs of
length at least three. Let $e_0$ and $e_3$ be the labels of the
neighbours of $v_0$ and of $v_3$ on the latter two arcs. Then
$e_3\prec e_0$ in the exterior of the block $0,\ldots,3$.
\end{lemma}

\begin{proof}
Take the trial with $K=\set{0,1,2,3}$ whose selected arcs on $V$
join $\set{v_0,v_3}$ to $\set{v_1,v_2}$. Both are odd and have length
at least three. The unselected arcs are
the edge $u_1u_2$, the arc of $U$ through the exterior, the arc of
$V$ between $v_1$ and $v_2$, and the arc of $V$ between $v_0$ and
$v_3$. With the four spokes they form two circuits. The first
consists of $u_1u_2$, two spokes and an odd arc. The second consists
of two spokes, the exterior arc of length $n-3$, and an even arc.
Both are even, so the trial is even.

The edges $u_0u_1$ and $u_2u_3$ are components of $D$. For
$k=0,\ldots,3$ let $e_k$ be the label of the neighbour of $v_k$ on
its selected arc. Since the selected arcs have length at least three,
the labels $e_0,\ldots,e_3$ are distinct and exterior, and the
component of $D$ at $v_k$ is the path $v_kv_ju_j$ with $j=e_k$. Give
it the letter $k$. The word of the first circuit is $12$. Read from
$u_0$ across the spoke, the second circuit has the word $0\,3\,\pi$,
where $\pi$ lists the letters of $e_0,\ldots,e_3$ in the order
$\prec$.

Suppose that $0$ precedes $3$ in $\pi$. Then $\pi$ does not begin
with $3$ and does not end with $0$, so $T$ has no loop. We show that
some two letters are joined by an odd number of edges of $T$. If
this fails, consider the letter $1$. It is joined to $2$ by the two
gaps of the first circuit, and its remaining two edges come from the
two neighbours of its single occurrence in the cyclic word
$0\,3\,\pi$. These two neighbours must be equal. This happens only if
$\pi$ begins with $1\,3$ or ends with $0\,1$. The same holds for the
letter $2$. Hence $\pi$ is $1\,3\,0\,2$ or $2\,3\,0\,1$, in which $3$
precedes $0$. The trial is therefore good by \Cref{lem:parity}(c),
against our assumption. Hence $3$ precedes $0$ in $\pi$.
\end{proof}

\begin{lemma}\label{lem:three}
Let $x_0,x_1,x_2$ be consecutive steps with absolute values
$a,b,c$.
\begin{enumerate}
\item If their signs are $(+,+,+)$, then at least one of the two
pairs is large, and $a+b+c<2n$.
\item If their signs are $(+,+,-)$, then $a+b<n$.
\item If their signs are $(+,-,+)$, then either $b>a+c$, or
$a+c-b=n+1$ and $0^-=3$.
\end{enumerate}
The corresponding statements hold for the sign patterns obtained by
reversal and by changing all signs, with $0^+=3$ for $(-,+,-)$.
Moreover, $02$ is a contact only if $x_0$ and $x_1$ form a pair with
$a+b=n+1$, and $03$ is a contact only in the second case of
\textup{(iii)} and its mirror image.
\end{lemma}

\begin{proof}
A change of all signs is a reversal of $V$, so it suffices to treat
the three patterns stated.

\subhd{Contacts}
Let $0\ell$ be a contact with $\ell\in\set{2,3}$, and reverse $V$ if
necessary so that $0^-=\ell$. If $x_0<0$, then
\Cref{lem:direct}(ii) gives $\ell=3$ and $1^+=2$, against
\Cref{lem:adj}. Hence $x_0>0$, and $x_{\ell-1}>0$ by reversal. By
\eqref{eq:contact} the sum $S$ of the $\ell$ steps is congruent to
$n+1$ modulo $2n$. For $\ell=2$ we have $4\le S\le 2n-6$, and for
$\ell=3$ we have $7-n\le S\le 3n-9$. In both cases $S=n+1$. This
proves the statement on the contact $02$. Let $\ell=3$ and suppose
that $x_1>0$. Then $a+b=n+1-c<n$, so $[0,2]=a+b$, and the vertices
$v_2$, $v_1$, $v_3$ are reached from $v_0$ after $n-a-b$, $n-a$ and
$n-1$ edges in the direction of $V$. This contradicts
\Cref{lem:direct}(i). Hence $x_1<0$, which is the second case of
(iii).

In the rest of the proof $03$ is not a contact.

\subhd{The pattern $(+,+,-)$}
A contact $13$ would need a pair. If $02$ is a contact, then
$0^-=2$ and $a+b=n+1$, so $\tau=n+1-c>0$. The selected arc of the
trial on $0$ and $3$ then leaves $v_0$ in the direction of $V$ and
does not contain the edge $v_0v_2$. This trial is therefore clean in
every case, and \eqref{eq:rules} with $\rho=b$ gives $a+b<n$.

\subhd{The pattern $(+,-,+)$}
No two of the labels $0,\ldots,3$ form a contact, so the trial on
$0$ and $3$ is clean. Here $\rho=-b$, and \eqref{eq:rules} gives
$b>\max(a,c)$. Suppose that $a+c>b$. Then
$0<\tau=a+c-b<\min(a,c)$, and by \Cref{lem:marks} the second marks of
$X$, $A$, $B$, $Y$ are exterior with the labels $1^-$, $0^+$, $3^-$,
$2^+$. Applying \eqref{eq:adj} to each of the three steps gives
\[
        3^-\prec 2^+\prec 1^-\prec 0^+ ,
\]
that is, $B\prec Y\prec X\prec A$, against \eqref{eq:forced}. Hence
$b\ge a+c$, and equality is excluded because the sum of the three
steps is not zero.

\subhd{The pattern $(+,+,+)$}
If both pairs are small, no two of the labels $0,\ldots,3$ form a
contact, the trial on $0$ and $3$ is clean, and the first line of
\eqref{eq:rules} fails. Hence one pair is large. Suppose that
$a+b+c>2n$. Each step is at most $n-3$, so both pairs have sum at
least $n+5$, there is again no contact, and the trial on $0$ and $3$
is clean. Now $0<\tau=a+b+c-2n<\min(a,c)$, all second marks are
exterior, and $X\prec A$ and $B\prec Y$ as in the proof of
\Cref{lem:normal}. By \eqref{eq:forced}, $A\prec B$, that is,
$0^+\prec 3^-$. On the other hand, in the direction of $V$ the arcs
from $v_0$ to $v_1$, from $v_1$ to $v_2$ and from $v_2$ to $v_3$ have
the odd lengths $n-a$, $n-b$ and $n-c$, and the arc from $v_3$ to
$v_0$ has the even length $\tau$. \Cref{lem:quad} applies with
$e_0=0^+$ and $e_3=3^-$ and gives $3^-\prec 0^+$. This contradiction
shows that $a+b+c<2n$.
\end{proof}

By (ii) and its mirror images, a large pair is preceded and followed
by a step of its own sign.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:ss}
Let $a,b,c$ be consecutive positive steps.
\begin{enumerate}
\item Let both pairs be large. Then $02$ and $13$ are not both
contacts, and
\[
\begin{array}{ll}
3^+\prec 0^-&\text{if neither is a contact},\\
3^+\prec 1^-&\text{if $02$ is a contact},\\
2^+\prec 0^-&\text{if $13$ is a contact}.
\end{array}
\]
\item Let $a+b<n$ and let $13$ be a contact. Then $2^-\prec 0^+$.
\end{enumerate}
The comparisons are made in the exterior of the block
$0,\ldots,3$.
\end{lemma}

\begin{proof}
(i) By \Cref{lem:three}(i), $a+b+c<2n$. The vertices $v_3$, $v_1$,
$v_2$ are reached from $v_0$, in the direction of $V$, after
$2n-a-b-c$, $n-a$ and $2n-a-b$ edges. The four arcs between them, in
the order $v_0,v_3,v_1,v_2$, have the lengths
\[
   2n-a-b-c,\qquad b+c-n,\qquad n-b,\qquad a+b-n ,
\]
of which the first is even and the others are odd. By
\Cref{lem:three}, $02$ is a contact exactly when $a+b=n+1$, and $13$
exactly when $b+c=n+1$.

If neither is a contact, \Cref{lem:quad} applies with $e_3=3^+$ and
$e_0=0^-$.

Let $02$ be a contact and consider the trial on $0$ and $3$. Here
$\tau=a+b+c-2n<0$, and the selected arc runs from $v_0$ through
$v_2$ and $v_1$ to $v_3$. Its first edge is $v_0v_2$, and the path
$v_0v_2u_2u_3$ is a component of $D$ of odd length. If $13$ is a
contact too, the last edge of the arc is $v_1v_3$, the path
$v_3v_1u_1u_0$ is a second such component, and $h=0$. Hence $13$ is
not a contact. The components of $D$ at $u_0$ and at $v_3$ are then
even paths that end at the exterior vertices with the labels $1^-$
and $3^+$. The word of $H$ is $XBXB$ if $1^-\prec 3^+$, so
$3^+\prec 1^-$. The case of the contact $13$ follows by reversal.

(ii) By \Cref{lem:three}, $b+c=n+1$ and $1^-=3$. In the direction of
$V$ the order is $v_0,v_2,v_3,v_1$, and the four arcs have the
lengths
\[
   n-a-b,\qquad n-c,\qquad 1,\qquad a .
\]
The first is at least three, because $02$ is not a contact across
the small pair $a,b$. Take the trial with $K=\set{0,1,2,3}$ whose
selected arcs on $V$ are the first and the third of these, which are
odd. The unselected arcs of $U$ have the lengths $1$ and $n-3$ and
those of $V$ the lengths $n-c$ and $a$. With the four spokes they
form one circuit, of even length. The edges $u_0u_1$, $u_2u_3$ and
$v_3v_1$ are components of $D$, and the components at $v_0$ and
$v_2$ are even paths that end at the exterior vertices with the
labels $0^+$ and $2^-$. Read from $u_1$ through $u_2$, the circuit
passes $v_2$, the exterior in the order $\prec$, and then $v_0$. If
$0^+\prec 2^-$, the two letters alternate and the trial is good by
\Cref{lem:parity}(b). Hence $2^-\prec 0^+$.
\end{proof}

\begin{lemma}\label{lem:small}
The rims have length $n\ge 9$.
\end{lemma}

\begin{proof}
The vertices $v_0,\ldots,v_3$ cut $V$ into four arcs with lengths
summing to $n$. Among the labels $0,\ldots,3$ only $02$, $13$ and
$03$ can be contacts, by \Cref{lem:adj}. By \Cref{lem:three}, a
contact $03$ needs steps of alternating signs and the other two need
a pair, and by \Cref{lem:ss}(i) the pairs $02$ and $13$ are not both
contacts. So at most one contact occurs.

If there is none, each arc has length at least two and $n\ge 8$.
Let $03$ be a contact, with $0^-=3$ after a reversal of $V$. The
steps are $a,-b,c$ with $a+c-b=n+1$, and the arcs in the order
$v_0,v_1,v_2,v_3$ have the lengths $n-a$, $b$, $n-c$, $1$, which are
at least $3,2,3,1$. Let $02$ be a contact with $0^-=2$; the case of
$13$ follows by reversal. The vertices $v_0,v_1,v_2$ cut $V$ into
arcs of lengths $n-a$, $n-b$ and $1$, and $v_3$ divides one of the
first two into an even arc and an odd arc. The odd one has length at
least three, since $v_3$ is not adjacent to $v_0$, $v_1$ or $v_2$.
The four lengths sum to at least $1+3+3+2$. In every case $n\ge 9$,
as $n$ is odd.
\end{proof}

In particular the trials on arcs of length $3$, $5$ and $7$ exist.

\begin{lemma}\label{lem:fourcontact}
If $0^-=4$, then the steps $x_0,\ldots,x_3$ are $a,-b,-c,d$ with
$a+d-b-c=n+1$. If $0^+=4$, they are $-a,b,c,-d$ with
$a+d-b-c=n+1$.
\end{lemma}

\begin{proof}
The second statement follows from the first by reversing $V$. Let
$0^-=4$, so that the sum of the four steps is congruent to $n+1$
modulo $2n$. Four positive steps have a sum strictly between $n+1$
and $3n-1$ by \Cref{lem:three}(i), so four steps of one sign do not
give a contact $04$.

Suppose that $x_0<0$. By \Cref{lem:direct}(ii) and \Cref{lem:adj},
$1^+=3$. By \Cref{lem:three} the steps $x_1,x_2$ are negative and
form a large pair. Then $x_3<0$, and all four steps are negative,
which is excluded. Hence $x_0>0$, and $x_3>0$ by reversal.

If exactly one of $x_1,x_2$ is negative, we may assume by reversal
that the steps are $a,-b,c,d$. By \Cref{lem:three}(iii) the sum of
the first three is $n+1$ or lies strictly between $1-n$ and $0$.
Adding $d$ gives a number strictly between $n+1$ and $3n+1$ or
between $1-n$ and $n+1$. Hence the steps are $a,-b,-c,d$. Here
$b+c<n$ by \Cref{lem:three}(ii), so the sum lies strictly between
$1-n$ and $3n+1$ and equals $n+1$.
\end{proof}
\section{Runs}\label{sec:runs}

A \emph{run} is a maximal sequence of consecutive steps of the same
sign.

\begin{lemma}\label{lem:fiveplus}
Let $a,b,c,d,e$ be five consecutive positive steps. Then
$a+b+c+d+e<2n$, the pairs $a,b$ and $d,e$ are small, and the pairs
$b,c$ and $c,d$ are large.
\end{lemma}

\begin{proof}
Put $S=a+b+c+d+e$. Among the labels $0,\ldots,5$ there is no contact
at distance one, three or four, by
\Cref{lem:adj,lem:three,lem:fourcontact}. A contact at distance two
has the form $i^-=i+2$ and needs a pair of sum $n+1$, and by
\Cref{lem:ss}(i) the pairs $i,i+2$ and $i+1,i+3$ are not both
contacts. By \Cref{lem:three}(i), of two pairs with a common step at
least one is large, and three consecutive steps have sum less than
$2n$.

We first show that $S<2n$. Suppose that $S>2n$; then $S<4n$.

\subhd{The labels $0$ and $5$ form no contact}
A contact would mean $S=3n-1$ or $S=3n+1$. If $S=3n-1$, then
$0^+=5$, and \Cref{lem:direct}(ii) gives $1^-\in\set{2,3,4}$ and
$4^+\in\set{1,2,3}$. Hence $1^-=3$ and $4^+=2$, so that $13$ and $24$
are both contacts, which is excluded. If $S=3n+1$, then $0^-=5$ and
$a+b>S-2n=n+1$. By reversal we may assume that $b+c>n$. Then
\Cref{lem:ss}(i) applies at the labels $0,\ldots,3$, where $02$ is
not a contact, and gives $3^+\prec 5$ or $2^+\prec 5$ in the exterior
of this block. The only exterior label before $5$ is $4$, and neither
$3^+=4$ nor $2^+=4$ is possible.

\subhd{The range $S>3n$}
Now $S\ge 3n+3$, so $a+b\ge n+5$ and $d+e\ge n+5$, and the labels $0$
and $5$ have no contact in the block. Here $\tau=S-4n<0$, the selected
arc of the trial on $0$ and $5$ has length $S-3n$, and this is less
than $a$ and less than $e$. Hence $v_1$ and $v_4$ lie on the
unselected arc, the second marks of $X$ and $Y$ are fixed, and those
of $A$ and $B$ are exterior. This contradicts \Cref{lem:words}(i).

\subhd{The range $2n<S<3n$}
Now $\tau=S-2n>0$. The selected arc of the trial on $0$ and $5$
leaves $v_0$ in the direction of $V$ and has length $3n-S$, and the
second marks of $A$ and $B$ are exterior with the labels $0^+$ and
$5^-$. We claim that the second mark of $X$ is fixed, or exterior
with $X\prec A$. The path $X$ starts $u_0u_1v_1$. If $v_1$ lies on the
selected arc, the next edge leads to $v_j$ with $j=1^-$, as in the
proof of \Cref{lem:marks}. If $j$ is exterior, then $X\prec A$ by
\eqref{eq:adj}. Otherwise $j=3$, and the path continues
$v_3u_3u_2v_2$, since $u_2u_3$ lies in $D$. If $a+b>n$, the vertex
$v_2$ is reached from $v_0$ after $2n-a-b$ edges. This exceeds
$3n-S$ because $c+d+e>n$, so the path ends at $v_2$ and the second
mark is fixed. If $a+b<n$, the vertex $v_2$ is reached after $n-a-b$
edges, an odd number. If it lies on the selected arc, the edge of $D$
at $v_2$ leads to $v_k$ with $k=2^-$. The label $k$ is exterior: by
the first paragraph it could only be $0$ or $4$, but $02$ is not a
contact across a small pair and $24$ is not a contact beside $13$. The second mark of $X$ is then $u_k$, and
\Cref{lem:ss}(ii) gives $2^-\prec 0^+$. This proves the claim. By
reversal the second mark of $Y$ is fixed, or exterior with
$B\prec Y$, and in the second case its label is $4^+$, or $3^+$ if
$24$ is a contact.

By \Cref{lem:words} all four second marks are exterior and
$X\prec A\prec B\prec Y$. In particular $v_1$ and $v_4$ lie on the
selected arc, which means $S-a<2n$ and $S-e<2n$. The pairs $a,b$ and
$c,d$ are therefore not both large, and neither are $b,c$ and $d,e$.
If $a,b$ were large, $c,d$ would be small and $b,c$ and $d,e$ large.
Hence $a,b$ is small, by reversal $d,e$ is small, and $b,c$ and $c,d$
are large. The second marks of $X$ and $Y$ now have the labels $1^-$
and $4^+$ if neither $13$ nor $24$ is a contact, $2^-$ and $4^+$ if
$13$ is a contact, and $1^-$ and $3^+$ if $24$ is a contact. In each
case \Cref{lem:ss}(i) at the labels $1,\ldots,4$ gives $Y\prec X$, a
contradiction.

\subhd{The pairs}
Thus $S<2n$, since $S$ is not divisible by $n$. Then $S-a<2n$ and
$S-e<2n$ again, and the argument of the preceding paragraph gives the
stated pattern of pairs.
\end{proof}

\begin{lemma}\label{lem:runs}
Both signs occur among the steps, and every run has length $1$, $2$,
$4$ or $5$. The first two and the last two steps of a run of length
at least two form small pairs, and the middle pair of a run of four
is large.
\end{lemma}

\begin{proof}
Let $x_0,\ldots,x_5$ be six consecutive steps of the same sign. By
\Cref{lem:fiveplus} for $x_0,\ldots,x_4$ the pair $x_1,x_2$ is large,
and by the same lemma for $x_1,\ldots,x_5$ it is small. Hence six such
steps do not exist. As $n\ge 9$, both signs occur, and every run has
length at most five and lies between two steps of the other sign. By
\Cref{lem:three}(ii) its first and its last pair are small. By
\Cref{lem:three}(i) two pairs with a common step are not both small,
which excludes length three and makes the middle pair of a run of
four large.
\end{proof}

\begin{lemma}\label{lem:runfive}
There is no run of length five.
\end{lemma}

\begin{proof}
Suppose that $x_0,\ldots,x_6$ are $-p,a,b,c,d,e,-q$, and put
$S=a+b+c+d+e$. By \Cref{lem:fiveplus}, $a+b<n$, $d+e<n$, $b+c>n$,
$c+d>n$ and $n+1<S<2n$.

We first show that
\begin{equation}\label{eq:fiveflank}
                      p<S-n\qquad\text{and}\qquad q<S-n .
\end{equation}
Suppose that $p>S-n$, and consider the trial on $0$ and $5$. The sum
$T=a+b+c+d-p$ of its five steps satisfies $0<T<n-e$. Hence $\tau=T$,
the selected arc leaves $v_0$ in the direction of $V$ and has length
$n-T>2$, and $05$ is not a contact. The sums
$-p$, $a-p$, $a+b-p$, $a+b+c-p$ of the first $k$ steps lie in
$(-n,n)$, so they are the displacements $[0,k]$ for $k=1,\ldots,4$.
The last of them is positive, because $b+c>n>p$. A positive one among
them is less than $T$, and a negative one is less than $T-n$, because
$c+d>n$. In both cases $v_k$ is reached from
$v_0$ after more than $n-T$ edges. The selected arc therefore
contains none of $v_1,\ldots,v_4$. The second marks of $X$ and $Y$
are fixed and those of $A$ and $B$ are exterior, against
\Cref{lem:words}(i). Hence $p<S-n$, as $S-n$ is odd, and $q<S-n$ by
reversal.

Now consider the trial on $0$ and $7$. The sum $T=S-p-q$ of its seven
steps satisfies $0<T<2n$ by \eqref{eq:fiveflank}. The vertices $v_1$
and $v_6$ are reached from $v_0$ after $p$ and $2n-S+p$ edges. Both
lie on the unselected arc. Indeed, if $T<n$ the selected arc leaves
$v_0$ in the direction of $V$ and has length $n-T<p$, and if $T>n$ it
leaves $v_0$ against this direction and the unselected arc has length
$2n-T>2n-S+p$. The second marks of $X$ and $Y$ are therefore $v_1$
and $v_6$.

Next we determine the neighbours of $v_0$. First,
$1^+\notin\set{2,\ldots,6}$: the labels $2$ and $4$ are excluded by
\Cref{lem:adj,lem:three}, the label $3$ because $a,b$ is a small
pair, the label $5$ by \Cref{lem:fourcontact}, and the label $6$
because $n+1<S<2n$. By \Cref{lem:direct}(ii), $0^-$ is then none of
the labels $2,\ldots,7$. Secondly,
$0^+\notin\set{2,3,4}$ by \Cref{lem:three,lem:fourcontact}, and
$0^+\ne 6$ because $n<S-p<2n$. Thirdly, $0^+\ne 7$: otherwise
$T=n-1$, the arc of length $n-1$ from $v_0$ to $v_7$ runs against the
direction of $V$ and meets $v_6$ before $v_1$, against
\Cref{lem:direct}(i). Hence $07$ is not a contact, and the neighbour
of $v_0$ on the selected arc has an exterior label or is $v_5$. The
second case requires $0^+=5$, and then $4^+=2$ by
\Cref{lem:direct}(ii) and \Cref{lem:three}. By reversal, the neighbour of $v_7$ on the
selected arc has an exterior label or is $v_2$, and the second case
requires $3^-=5$. By \Cref{lem:ss}(i), $24$ and $35$ are not both
contacts, so at most one of the two second cases occurs. If neither occurs, the second
marks of $A$ and $B$ are exterior, against \Cref{lem:words}(i).

By reversal we may assume that $0^+=5$ and that the selected arc
leaves $v_0$ in the direction of $V$. Then $T<n$ and
$a+b+c+d-p=n-1$. Consequently $[0,4]=n-1-d$, the vertex $v_4$ is
reached from $v_0$ after $d+1$ edges, and $d+1<p$ because
$a+b+c>n$. The path $A$ starts $v_0v_5u_5u_4v_4$, since $u_4u_5$ lies
in $D$.

If $v_4$ lies on the unselected arc, the path ends there. Read from
$v_0$, the unselected arc runs against the direction of $V$ and
passes $v_6$, $v_1$ and $v_4$ in this order. The word of $H$ is
$XAYXABYB$, in which no two consecutive letters are equal and $A$ and
$Y$ are consecutive exactly once. It is good.

If $v_4$ lies on the selected arc, then, $d+1$ being odd, the edge of
$D$ at $v_4$ leads to $v_j$ with $j=4^-$. This label is exterior. It
differs from $3$ and $5$ by \Cref{lem:adj}, from $0$ because the
neighbours of $v_0$ are $v_5$ and a vertex with an exterior label,
from $2$ because $4^+=2$, from $6$ because $d,e$ is a small pair, and
from $1$ and $7$ by \Cref{lem:three}, since the steps $a,b,c$ and
$d,e,-q$ do not alternate in sign. The second marks
of $A$ and $B$ are then exterior, against \Cref{lem:words}(i).
\end{proof}

By \Cref{lem:runs,lem:runfive} every run has length $1$, $2$ or $4$,
and a pair is large exactly when it is the middle pair of a run of
four. By \Cref{lem:three} a contact at distance two occurs only
across such a pair.
\section{Five consecutive steps}\label{sec:five}

For five steps the inequalities \eqref{eq:rules} hold without the
hypothesis that the trial is clean, as long as the two ends of the
block do not form a contact.

\begin{lemma}\label{lem:five}
Let $x_0,\ldots,x_4$ be consecutive steps, and let
$\alpha=x_0$, $\rho=[1,4]$ and $\beta=x_4$.
\begin{enumerate}
\item If $05$ is not a contact, then \eqref{eq:rules} holds for
$\alpha,\rho,\beta$.
\item If $0^-=5$, then one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\alpha>0$, $\beta>0$, $\rho<0$ and $\alpha+\rho+\beta=n+1$.
\item The steps are $-a,-b,c,-d,e$ with $b+d-c=n+1$ and $e=a+2$, and
$1^+=4$.
\item The steps are $e,-d,c,-b,-a$ with $b+d-c=n+1$ and $e=a+2$, and
$1^+=4$.
\end{enumerate}
If $0^+=5$, one of these holds after all steps are negated.
\end{enumerate}
\end{lemma}

In particular, if $05$ is a contact, then either $\alpha$ and $\beta$
have the same sign and $\rho$ the opposite sign, or the signs of the
five steps are
\begin{equation}\label{eq:patterns}
 (-,-,+,-,+),\qquad (+,-,+,-,-),\qquad (+,+,-,+,-)\qquad\text{or}\qquad
 (-,+,-,+,+).
\end{equation}

\begin{proof}
(ii) Let $0^-=5$; the case $0^+=5$ follows by reversing $V$. The sum
of the five steps is congruent to $n+1$ modulo $2n$.

Suppose that $\alpha>0$ and $\beta>0$. Then
$5-n\le\alpha+\rho+\beta\le 3n-7$, so $\alpha+\rho+\beta=n+1$. The
arc of length $n-1$ from $v_0$ to $v_5$ follows the direction of $V$,
and on it $v_1$ and $v_4$ are reached after $n-\alpha$ and $\beta-1$
edges. By \Cref{lem:direct}(i), $n-\alpha<\beta-1$, which is
$\rho<0$. This is (a).

Otherwise one of $\alpha,\beta$ is negative, and by reversal we may
assume that $x_0<0$. By \Cref{lem:direct}(ii) and \Cref{lem:adj},
$1^+$ is $3$ or $4$. If
$1^+=3$, the steps $x_1,x_2$ form a negative pair of sum $-n-1$, which
is the middle pair of a run of four. The steps $x_0,x_1,x_2$ are then
negative with a small first pair, and \Cref{lem:ss}(ii), applied
after a reversal of $V$, gives $2^+\prec 0^-=5$ in the exterior of
the block $0,\ldots,3$. Hence $2^+=4$, which is impossible because
$x_2,x_3$ is a small pair. So $1^+=4$, and by \Cref{lem:three} the
steps $x_1,x_2,x_3$ are $-b,c,-d$ with $b+d-c=n+1$. With $x_0=-a$ the
sum of the five steps is $x_4-a-n-1$, so $x_4-a\equiv 2$ modulo $2n$
and $x_4=a+2$. This is (b), and (c) is its image under reversal.

(i) Let $05$ be not a contact, and consider the trial on $0$ and $5$.
If it is clean, \Cref{lem:normal} applies. Otherwise an edge of $D$
on $V$ joins one of $v_0,v_1,v_4,v_5$ to some $v_j$ with
$0\le j\le 5$.

\subhd{An edge of $D$ at $v_0$ or $v_5$}
By reversal let the edge be $v_0v_j$ with $j\in\set{2,3,4}$, and
reverse $V$ if necessary so that $x_0=a>0$. By
\Cref{lem:three,lem:fourcontact}, $0^-=j$. The edge is the first edge
of the selected arc, hence $\tau<0$.

Let $j=4$. The first four steps are $a,-b,-c,d$ with
$a+d-b-c=n+1$, and the sum of the five steps is $n+1+x_4$. Since
$\tau<0$, the last step is positive. Now $\rho=n+1-a>0$ and
$\rho+\alpha>n$, so the first line of \eqref{eq:rules} holds.

Let $j=2$. Then $a,b$ is the middle pair of a run of four with
$a+b=n+1$, so the first four steps are $a,b,c,-d$ with $b+c<n$. If
the last step were $e>0$, then $c-d+e$ would be negative or equal to
$n+1$ by \Cref{lem:three}(iii), and $\tau=\red{n+1+c-d+e}$ would be
positive. Hence the steps are $a,b,c,-d,-e$, where $d+e<n$ because
$-d,-e$ begin a run. The sum is $n+1+c-d-e$, and $\tau<0$ gives
$c\ge d+e$. Equality would make $05$
a contact, so $c>d+e$. In the direction of $V$ the vertices
$v_1,v_3,v_4,v_5,v_2$ are reached from $v_0$ after
\[
   b-1\;<\;n-1-c\;<\;n-1-c+d\;<\;n-1-c+d+e\;<\;n-1
\]
edges; the first inequality is $b+c<n$. The selected arc consists of
the edge $v_0v_2$ and the arc from $v_2$ to $v_5$ against the
direction of $V$, and it contains none of $v_1,v_3,v_4$. The path $A$
is $v_0v_2u_2u_3v_3$, and the second marks of $X$ and $Y$ are $v_1$
and $v_4$. The neighbour of $v_5$ on the selected arc has an exterior
label, since $25$ is not a contact by \Cref{lem:three}. The word of
$H$ is therefore $XAXAYBYB$. No two consecutive letters of it are
equal, and $A$ and $Y$ are consecutive exactly once, so the trial is
good. This case does not occur.

Let $j=3$. The first three steps are $a,-b,c$ with $a+c-b=n+1$, and
the sum of the five steps is $n+1+x_3+x_4$. If $x_3$ and $x_4$ are
positive, then $c,x_3,x_4$ begin a run of four and $x_3+x_4>n$. If
both are negative, they begin a run and $|x_3|+|x_4|<n$. In both
cases $\tau>0$, so $x_3$ and $x_4$ have different signs.

Suppose that the steps are $a,-b,c,d,-e$. Then $c+d<n$, and $\tau<0$
gives $d>e$, as $d=e$ would make $05$ a contact. The vertices
$v_1,v_2,v_4,v_5,v_3$ are reached from $v_0$ after
\[
   n-a\;<\;c-1\;<\;n-1-d\;<\;n-1-d+e\;<\;n-1
\]
edges. The path $A$ is $v_0v_3u_3u_2v_2$, the second marks of $X$ and
$Y$ are $v_1$ and $v_4$, and the neighbour of $v_5$ on the selected
arc has an exterior label, because $d-e\ge 2$. The word is again
$XAXAYBYB$, and the trial is good.

Suppose that the steps are $a,-b,c,-d,e$. Then $\tau<0$ gives $e>d$,
and \Cref{lem:three}(iii) for $c,-d,e$ gives $c+e-d=n+1$ and
$2^-=5$. From $a\le n-3$ and $e\le n-3$ we get $b<c$ and $d<c$, so
$b+d-c\ne n+1$ and \Cref{lem:three}(iii) for $-b,c,-d$ gives
$c>b+d$. The vertices $v_4,v_1,v_5,v_2,v_3$ are reached from $v_0$
after
\[
             d-1\;<\;c-b-1\;<\;c-2\;<\;c-1\;<\;n-1
\]
edges. The selected arc runs from $v_0$ through $v_3$ and $v_2$ to
$v_5$, its first and last edges are $v_0v_3$ and $v_2v_5$, and the
path $v_0v_3u_3u_2v_2v_5$ is a component of $D$ of odd length. Hence
$h=2$. The second marks of $X$ and $Y$ are $v_1$ and $v_4$, and $v_4$
precedes $v_1$ on the unselected arc from $v_0$. The word is $XYXY$,
and the trial is good.

\subhd{An edge of $D$ at $v_1$ or $v_4$ only}
The edge joins two of $v_1,\ldots,v_4$. By reversal it is $v_1v_3$
or $v_1v_4$.

Let it be $v_1v_3$. The steps $x_1,x_2$ form the middle pair of a run
of four, and after a reversal of $V$ the steps are $a,b,c,d,-e$ with
$b+c=n+1$, $a+b<n$ and $c+d<n$. The sum $n+1+a+d-e$ of the five steps
lies strictly between $0$ and $2n$. If it is less than $n$, then
$\tau>a$ and $v_1$ does not lie on the selected arc. Hence $\tau<0$,
the selected arc has length $1+a+d-e$, and it contains $v_1$ only if
this exceeds $a$. So $d\ge e$, and $d>e$ because $[3,5]\ne 0$. Now
$\rho=d+1-n<0$, and the third line of \eqref{eq:rules} for
$-\alpha,-\rho,-\beta$ reads $n-1-d+e<n$, which holds.

Let it be $v_1v_4$, with $1^-=4$ after a reversal of $V$. By the
remark after \Cref{lem:marks} the edge of $D$ at $v_1$ leads to the label
$1^{-\sig\alpha}$ and the edge of $D$ at $v_4$ to the label
$4^{\sig\beta}$. Hence $\alpha>0$ and $\beta>0$. Here $\rho=1-n$, and
the fourth line of \eqref{eq:rules} for $-\alpha,-\rho,-\beta$ reads
$n-1>\max(\alpha,\beta)$, which holds.
\end{proof}

We collect the conditions for a contact $i^-=j$ with $i<j$ at the
distances two to four, in terms of the steps from $i$ to $j$:
\begin{equation}\label{eq:contacts}
\begin{array}{c|l|l}
 j-i& \text{steps}&\text{condition}\\ \hline
 2 & a,b & a+b=n+1\\
 3 & a,-b,c & a+c-b=n+1\\
 4 & a,-b,-c,d & a+d-b-c=n+1
\end{array}
\end{equation}
For $i^+=j$ the steps are negated. A contact at distance two occurs
only across the middle pair of a run of four, and a contact at
distance five is described by \Cref{lem:five}(ii). At the distances
six and seven we use \eqref{eq:contact}.
\section{Runs of four}\label{sec:four}

A run of length two is a \emph{doublet}, and a run of length one is a
\emph{singleton}. The two steps of a doublet form a small pair. Let a
singleton have the absolute value $b$ and let its two neighbours have
the absolute values $a$ and $c$. By \Cref{lem:three}(iii) the
singleton is either \emph{high}, with $b>a+c$, or \emph{low}, with
$a+c-b=n+1$. A low singleton is smaller in absolute value than each
of its neighbours, because every step is at most $n-3$, and the
labels at the two ends of the three steps form a contact.

When \Cref{lem:five}(i) is applied below, the two ends of the five
steps form no contact because their signs fit neither alternative
stated with \eqref{eq:patterns}. We do not repeat this each time.

\begin{lemma}\label{lem:low}
A low singleton is not adjacent to a doublet. Of two adjacent
singletons one is high and one is low, and three consecutive
singletons are not low, high, low in this order.
\end{lemma}

\begin{proof}
A low singleton before a doublet gives steps $z,-p,a,b,-u$ with
$z+a-p=n+1$, up to a change of all signs. Here $\rho=a+b-p>0$ and
$\alpha+\rho=n+1+b>n$, against the second line of \eqref{eq:rules}
and \Cref{lem:five}(i). The case of a low singleton after a doublet
follows by reversal.

Two adjacent singletons are not both high, since each would exceed
the other, and not both low, since each would be smaller than the
other.

Let the steps be $a,-b,c,-d,f$ with low singletons $-b$ and $-d$ and
a high singleton $c$. Then $\rho=c-b-d>0$, and
$\rho+a=n+1-d$ and $\rho+f=n+1-b$ are less than $n$, against the
first line of \eqref{eq:rules}.
\end{proof}

\begin{lemma}\label{lem:flank}
Let $a,b,c,d$ be a run of four, between the steps $-p$ and $-q$, and
put $e=b+c-n$. Then $e\ge 3$, the steps $-p$ and $-q$ are singletons,
and
\begin{equation}\label{eq:pbound}
                    p<a+e,\qquad q<d+e .
\end{equation}
Consequently no two labels form a contact at distance two.
\end{lemma}

\begin{proof}
By \Cref{lem:runs} the pairs $a,b$ and $c,d$ are small and $b,c$ is
large. Thus $e$ is positive and odd, $a+e<c$, $d+e<b$ and
$a+d+e<n$.

For the steps $-p,a,b,c,d$ we have $\rho=a+b+c-2n=a+e-n<0$, and the
second line of \eqref{eq:rules} for $-\alpha,-\rho,-\beta$ reads
$p+n-a-e<n$. This is the first bound, and the second follows by
reversal. If $-p$ were preceded by a negative step $-z$, the steps
$-z,-p,a,b,c$ would have $\rho=a+b-p$, which is positive by the
first bound, and $\rho+c=n+a+e-p>n$, against the third line of
\eqref{eq:rules}. Hence $-p$ and, by reversal, $-q$ are singletons.

Suppose that $e=1$. Then $p<a$, as $p=a$ would give $[0,2]=0$, and
$2^-=4$ in the numbering in which the steps $-p,a,b,c,d$ are
$x_0,\ldots,x_4$. Consider the trial on $0$ and $5$. The sum of the
five steps is $n+1+a+d-p$, which lies between $n$ and $2n$, so
$\tau<0$ and the selected arc leaves $v_0$ against the direction of
$V$ and has length $L=1+a+d-p$. Against this direction $v_1$, $v_4$
and $v_3$ are reached from $v_0$ after $n-p$, $1+a-p$ and $a+b-p$
edges. Since $a+d+1<n$ and $b>d+1$, the vertices $v_1$ and $v_3$ lie
on the unselected arc and $v_4$ on the selected arc. The edge of $D$
at $v_4$ leads to $4^+=2$, and the path $Y$ is
$u_5u_4v_4v_2u_2u_3v_3$. The second marks of $X$ and $Y$ are
therefore fixed. The labels $0$ and $5$ form no contact with a label
of the block, by \Cref{lem:three,lem:fourcontact} and because
$1<L$, so the second marks of $A$ and $B$ are exterior. This
contradicts \Cref{lem:words}(i). Hence $e\ge 3$.

A contact at distance two needs a pair of sum $n+1$. Every large pair
is the middle pair of a run of four, and its sum is at least $n+3$.
\end{proof}

\begin{lemma}\label{lem:outer}
The following comparisons hold in the exterior of the block
$0,\ldots,3$.
\begin{equation}\label{eq:outer}
\begin{array}{l|l|l}
\text{steps }x_0,x_1,x_2&\text{conditions}&\text{comparison}\\ \hline
 a,b,c & a+b>n,\ b+c<n & 2^+\prec 3^+\\
 a,b,c & a+b<n,\ b+c>n & 0^-\prec 1^-\\
 -p,a,b &p<a,\ a+b<n&0^+\prec 1^+
\end{array}
\end{equation}
\end{lemma}

\begin{proof}
No two of the labels $0,\ldots,3$ form a contact, by
\Cref{lem:three,lem:flank}, so the trial on $0$ and $3$ is clean. In
the first line $\tau=a+b+c-2n<0$. By the criterion in the proof of
\Cref{lem:normal}, the second mark of $X$ is fixed because $b+c<n$,
and that of $Y$ is exterior because $a+b>n$. The second marks of $B$
and $Y$ have the labels $3^+$ and $2^+$, and \Cref{lem:words}(ii)
gives $Y\prec B$. The second line is the first after reversal. In
the third line $\tau=a+b-p>0$, the second mark of $Y$ is fixed
because $p<a$, and that of $X$ is exterior because $a+b<n$. The
second marks of $A$ and $X$ have the labels $0^+$ and $1^+$, and
\Cref{lem:words}(ii) gives $A\prec X$.
\end{proof}

\begin{lemma}\label{lem:nolowfour}
A run of four is not preceded by a low singleton.
\end{lemma}

\begin{proof}
Suppose that the steps $z,-p,a,b,c,d$ occur, where $a,b,c,d$ is a run
of four and $z+a-p=n+1$. By \Cref{lem:low} the step $z$ is the last
step of a run of four or a high singleton.

\subhd{The step $z$ ends a run of four}
Let $x_0,\ldots,x_5$ be $v,w,z,-p,a,b$. Then $v+w>n$, $w+z<n$,
$p<a$ and $a+b<n$. The first line of \eqref{eq:outer}, the third
line at the labels $3,\ldots,6$, and \eqref{eq:adj} at the steps
$x_3$ and $x_2$ give
\[
           2^+\prec 3^+,\qquad 3^+\prec 4^+,\qquad 4^+\prec 3^-,\qquad
           3^-\prec 2^+ .
\]
The labels $2^+$, $3^+$, $3^-$ and $4^+$ are exterior to the block
$0,\ldots,6$. Indeed, there is no contact at distance two, the only
contact at distance three is $2^-=5$, and none of the lists of four
consecutive steps has the signs required by \Cref{lem:fourcontact}.
The four comparisons therefore hold in the exterior of
$0,\ldots,6$, where they contradict one another.

\subhd{The step $z$ is a high singleton}
Let $-w$ be the step before $z$. For the five steps $-w,z,-p,a,b$ we
have $\rho=1-n$, and the second line of \eqref{eq:rules} for
$-\alpha,-\rho,-\beta$ would read $w+n-1<n$. By
\Cref{lem:five} the ends of these five steps form a contact. The
signs are $(-,+,-,+,+)$, so the steps have the form (c) of that
lemma after negation, and $w=b+2$.

The step $-w$ is not a singleton: next to the high singleton $z$ it
would be low, and $-w,z,-p$ would be low, high, low, against
\Cref{lem:low}. Let $-u$ be the step before $-w$. Then $u+w<n$, and
$c>u+2$ because $b+c>n$. Let $x_0,\ldots,x_6$ be
\[
                        -u,-w,z,-p,a,b,c .
\]
For the trial on $0$ and $7$ we have $\rho=[1,6]=n-1$, and the third
line of \eqref{eq:rules} fails. We show that this trial is clean,
which contradicts \Cref{lem:normal}.

Up to distance four the only contact in the block is $2^-=5$: there
is none at distance two, the singleton $z$ is high, and no four
consecutive steps have the signs of \Cref{lem:fourcontact}. The sums
of five, six and seven consecutive steps are
\[
\begin{array}{c|ccc}
\text{steps}&\text{from }0&\text{from }1&\text{from }2\\ \hline
5&n+1-u-w&n-1&2n+1+e\\
6&n-1-u&n-1+c\\
7&n-1-u+c
\end{array}
\qquad (e=b+c-n).
\]
By \eqref{eq:contact} the only further contact is $1^+=6$; here we
use $u+w<n$, $3\le e\le n-4$ and $c>u+2$. Thus the labels $0$ and $7$
form no contact in the block. The edge $v_1v_6$ does not lie in $D$,
since the edge of $D$ at $v_6$ leads to the label
$6^{\sig\beta}=6^+$, which is not $1$. The trial is clean.
\end{proof}

\begin{lemma}\label{lem:nofour}
There is no run of four.
\end{lemma}

\begin{proof}
Suppose that $a,b,c,d$ is a run of four, preceded by $-p$. By
\Cref{lem:flank,lem:nolowfour} the step $-p$ is a high singleton.

\subhd{The step before $-p$}
Let $z$ be this step. Suppose that $z$ is a singleton. It is low by
\Cref{lem:low}. With $-w,z,-p,a,b,c$ as $x_0,\ldots,x_5$ this means
$3^-=0$. The second line of \eqref{eq:outer} at the labels
$3,\ldots,6$ gives $3^-\prec 4^-$ in the exterior of this block, so
$4^-$ is $1$ or $2$. Neither is possible, since $-p$ is high and
there is no contact at distance two.

Hence $z$ is the last step of a doublet or of a run of four. Let $w$
be the step before it; then $W=w+z<n$. For the five steps
$w,z,-p,a,b$ we have $\rho=z+a-p<0$, and $-\rho<b$ by
\eqref{eq:pbound}. The fourth line of \eqref{eq:rules} for
$-\alpha,-\rho,-\beta$ fails, so by \Cref{lem:five} the ends of these
five steps form a contact, of the form (a). Thus
\begin{equation}\label{eq:joint}
                     W-p+a+b=n+1,\qquad W\le c ,
\end{equation}
where the bound follows from $p<a+b+c-n$. In particular $p<W$.

\subhd{The steps $w,z$ end a run of four}
Let $x_0,\ldots,x_6$ be $v,w,z,-p,a,b,c$. The configuration is
symmetric under reversal, so $a+b\le v$ as well. In the block
$0,\ldots,7$ the only contact that involves one of the labels
$1,\ldots,6$ is $1^-=6$. Indeed, up to distance four there is none,
as before. The sums of five consecutive steps from $0$ and from $2$
are $n+1+v-b$ and $n+1+c-w$, and the sums of six consecutive steps
are $n+1+v$ and $n+1+c$. All four lie strictly between $n+1$ and
$2n$.

By the first two lines of \eqref{eq:outer}, at the labels
$0,\ldots,3$ and $4,\ldots,7$, and by \eqref{eq:adj} at the three
steps between,
\begin{equation}\label{eq:chainfour}
          4^-\prec 5^-\prec 4^+\prec 3^-\prec 2^+\prec 3^+ .
\end{equation}
These six labels are exterior to $0,\ldots,7$, and the comparisons
hold in the exterior of this block.

Consider the trial on $1$ and $4$, with the steps $w,z,-p$. It is
clean, and $\tau=W-p=n+1-a-b$ is positive, less than $w$ and less
than $n-p$. Hence all four second marks are exterior, with the
labels $2^-$, $1^+$, $4^-$, $3^-$ for $X$, $A$, $B$, $Y$. Here
$X\prec A$ by \eqref{eq:adj} and $B\prec Y$ by \eqref{eq:chainfour},
so \eqref{eq:forced} gives
\[
  2^-\prec 1^+\prec 4^-\prec 3^- .
\]
By reversal, the trial on $3$ and $6$ gives
\[
  4^+\prec 3^+\prec 6^-\prec 5^+ .
\]
Both chains hold in the exterior of $0,\ldots,7$. Indeed, $1^-=6$
puts $1^+$ and $6^-$ outside the block, and none of $2,3,4,5$
has a neighbour in the block on $V$.
Finally consider the trial on $2$ and $5$, with the steps $z,-p,a$.
It is clean, $\tau=z+a-p$ is negative, and $-\tau$ is less than
$n-z$ and less than $n-a$. All four second marks are exterior, with
the labels $3^-$, $2^-$, $5^+$, $4^+$ for $X$, $A$, $B$, $Y$. These
labels are exterior to $0,\ldots,7$, and the three chains give
\[
   2^-\prec 4^+\prec 3^-\prec 5^+ ,
\]
that is, $A\prec Y\prec X\prec B$. The word of the trial is
$XABY\,AYXB$. No two consecutive letters of it are equal, and $X$ and
$A$ are consecutive exactly once. The trial is good, a contradiction.

\subhd{The steps $w,z$ form a doublet}
Let $-v$ be the step before $w$, and let $x_0,\ldots,x_6$ be
\[
                       -v,w,z,-p,a,b,c .
\]
For the trial on $0$ and $7$ we have $\rho=[1,6]=1-n$ by
\eqref{eq:joint}, and the second line of \eqref{eq:rules} for
$-\alpha,-\rho,-\beta$ would read $v+n-1<n$. Hence this trial is not
clean.

Up to distance three there is no contact in the block, and at
distance four only $0^+=4$ has the right signs. It would need
$v+p-W=n+1$, but $v+p-W<v$. The sums of five and six consecutive
steps are
\[
\begin{array}{c|ccc}
\text{steps}&\text{from }0&\text{from }1&\text{from }2\\ \hline
5&n+1-v-b&n+1&n+1+c-w\\
6&n+1-v&n+1+c
\end{array}
\]
The sum $n+1-v$ equals $n-1$ only for $v=2$, and then $6^-=0$. In
that case \Cref{lem:direct}(ii) gives $5^+\in\set{1,\ldots,4}$, but
the label $5$ forms no contact with these labels. Hence $v\ne 2$, and
by \eqref{eq:contact} the only contact among the labels
$0,\ldots,7$, apart from a possible contact $07$, is $1^-=6$. The
edge $v_1v_6$ does not lie in $D$, since the edge of $D$ at $v_1$
leads to the label $1^{-\sig\alpha}=1^+$. As the trial is not clean,
$07$ is a contact. The sum $n+1+c-v$ of the seven steps is therefore
$n+1$ or $n-1$. If it were $n+1$, then $0^-=7$ and
\Cref{lem:direct}(ii) would give $1^+\in\set{2,\ldots,6}$, which is
false. Hence
\[
                   v=c+2>W .
\]

Suppose that $-v$ is preceded by a negative step $-u$. Then
$u+v<n$. For the five steps $-u,-v,w,z,-p$ we have
$\rho=W-v<0$, and $-\rho+u<n$ and $-\rho+p<n$. This contradicts the
first line of \eqref{eq:rules} for $-\alpha,-\rho,-\beta$. Hence
$-v$ is a singleton, preceded by a step $u>0$. Since $v>w$, it is
high, and $v>u+w$.

Now let $x_0,\ldots,x_6$ be
\[
                       u,-v,w,z,-p,a,b .
\]
For the trial on $0$ and $7$ we have
$\rho=[1,6]=n+1-v-b=-(1+e)$ with $e=b+c-n$, and $1+e<b$. The fourth
line of \eqref{eq:rules} for $-\alpha,-\rho,-\beta$ fails, so this
trial is not clean either. Here $\tau=n+1+u-v$, and
$0<\tau<n-1$ because $v>u+w$. Among the labels $1,\ldots,7$ the only
contact is $2^-=7$, by the preceding paragraphs. The label $0$ forms
no contact in the block: up to distance four this follows from the
signs and because $-v$ is high, at distance five from
\eqref{eq:patterns}, at distance six because the sum $u-1-e$ of the
six steps lies strictly between $1-n$ and $n-1$, and at distance
seven because $\tau<n-1$. The edge of $D$ at $v_7$ leads to the label
$7^-$, which is not $2$, and the labels $1$ and $6$ form no contact
in the block. The trial is clean, a contradiction.
\end{proof}
\section{Doublets and singletons}\label{sec:double}

By \Cref{lem:runs,lem:runfive,lem:nofour} every run is a singleton or
a doublet. Hence no pair is large, and no two labels form a contact
at distance two. The runs alternate in sign around $U$, so their
number is even, and as $n$ is odd they are neither all singletons nor
all doublets. Consider a maximal sequence of consecutive singletons.
Its first and its last member are adjacent to doublets and are high
by \Cref{lem:low}, high and low singletons alternate in it, and it
does not contain low, high, low. It therefore consists of one high
singleton, or of three singletons that are high, low, high.

In the forms (b) and (c) of \Cref{lem:five}(ii) the step $c$ is a low
singleton and the steps $-a$ and $-b$ form a doublet next to it, against
\Cref{lem:low}. Hence
\begin{equation}\label{eq:fivecontact}
   0^-=5\quad\Longrightarrow\quad
   \alpha>0,\quad\beta>0,\quad\rho<0,\quad\alpha+\rho+\beta=n+1 ,
\end{equation}
and if $0^+=5$, the same holds for $-\alpha,-\rho,-\beta$.

The \emph{size} of a doublet is the sum of the absolute values of its
two steps. It is even and less than $n$.

\begin{lemma}\label{lem:shortfirst}
Let the steps $x_0,x_1,x_2$ be $s,-u,-v$ with $s>u+v$. Then
\begin{equation}\label{eq:shortfirst}
            1^-\prec 3^-\qquad\text{or}\qquad 2^-\prec 3^-
\end{equation}
in the exterior of the block $0,\ldots,3$.
\end{lemma}

\begin{proof}
No two of the labels $0,\ldots,3$ form a contact, so the trial on $0$
and $3$ is clean. Here $\tau=s-u-v$ is positive, less than $s$ and
less than $n-v$. By the criterion in the proof of \Cref{lem:normal}
all four second marks are exterior, with the labels $1^-$, $0^+$,
$3^-$, $2^-$ for $X$, $A$, $B$, $Y$. By \Cref{lem:first} one of
$1^-$, $0^+$, $2^-$ precedes $3^-$, and $1^-\prec 0^+$ by
\eqref{eq:adj}.
\end{proof}

\begin{lemma}\label{lem:dd}
Let $a,b$ and $-c,-d$ be adjacent doublets of sizes $P=a+b$ and
$Q=c+d$, between the steps $-x$ and $z$:
\[
                     -x,a,b,-c,-d,z .
\]
Then $P\ne Q$. If $P>Q$, then $P>x+c$ and $z>Q$, and one of the
following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $b>Q$ and
\begin{equation}\label{eq:valley}
              b+z>n+Q .
\end{equation}
\item $b<Q$, and the labels at the two ends of the five steps
$a,b,-c,-d,z$ form a contact.
\end{enumerate}
\end{lemma}

\begin{proof}
If $P=Q$, the four steps of the two doublets have sum zero, which is
impossible. Let $P>Q$.

For the five steps $-x,a,b,-c,-d$ we have $\alpha<0$, $\beta<0$ and
$\rho=P-c>0$. Their ends form no contact: by \eqref{eq:fivecontact}
this would require $x+Q-P=n+1$, but $x+Q-P<x$. By \Cref{lem:five}(i)
the fourth line of \eqref{eq:rules} holds, and it gives $P-c>x$.

For the five steps $a,b,-c,-d,z$ we have $\alpha>0$, $\beta>0$ and
$\rho=b-Q$, which is not zero. Let $b>Q$. Then $\rho>0$, the ends
form no contact by \eqref{eq:fivecontact}, and the first line of
\eqref{eq:rules} gives $b-Q+\max(a,z)>n$. Since $b-Q+a=P-Q<n$, this
is \eqref{eq:valley}, and $z>n+Q-b>Q$. Let $b<Q$. Then $\rho<0$, and
the fourth line of \eqref{eq:rules} for $-\alpha,-\rho,-\beta$ would
give $Q-b>a$, that is, $Q>P$. By \Cref{lem:five}(i) the ends form a
contact, and by \eqref{eq:fivecontact} $a+b-Q+z=n+1$. Hence
$z=n+1+Q-P>Q$.
\end{proof}

The lemma applies also after a reversal and after a change of all
signs. In each case the doublet of the smaller size is followed, on
the side away from the other doublet, by a step whose absolute value
exceeds this size.

\begin{lemma}\label{lem:no5}
No two labels form a contact at distance five. Consequently
\eqref{eq:rules} holds for every five consecutive steps.
\end{lemma}

\begin{proof}
The second statement follows from the first by \Cref{lem:five}(i).
Suppose that $05$ is a contact, with steps $x_0,\ldots,x_4$. By
reversing $V$ we may assume that $0^-=5$. By
\eqref{eq:fivecontact}, $x_0>0$, $x_4>0$, $\rho<0$ and
$\alpha+\rho+\beta=n+1$.

One of the pairs $x_0,x_1$ and $x_3,x_4$ is a doublet. Otherwise
$x_1<0$ and $x_3<0$, so $x_2>0$, and the steps are $a,-b,c,-d,f$ with
a singleton $c$. If $c$ is high, then $\rho=c-b-d>0$. If $c$ is low,
then $b+d-c=n+1$ and $\rho=n-1>0$. Both contradict $\rho<0$.

By reversal we may assume that $x_0,x_1$ is a doublet $a,b$. Then
$x_2=-c<0$ and $x_4=z>0$, and the five steps are
\[
             a,b,-c,-d,z\qquad\text{or}\qquad a,b,-c,d,z .
\]
In the first case $-c,-d$ is a doublet and $c+d<n$. In the second
case $d,z$ is a doublet, and $-c$ is a singleton next to a doublet,
so it is high and $c>b+d$. In both cases the sum $x_1+x_2+x_3$ lies
in $(-n,n)$, so it equals $\rho$. Put
\[
        P=a+b,\qquad m=-\rho>0,\qquad L=a-m=n+1-z .
\]
Then $0<L<a$. In the first case $P-c=L+d$, and in the second
$P-c=L-d=n+1-z-d>0$ because $d+z<n$. In both cases $c<P$.

The step before $a$ is negative. It is a singleton or the second step
of a doublet.

\subhd{A singleton before $a$}
Let it be $-v$, preceded by $u$. It is high because it is next to a
doublet, so $v>u+a$. Let $x_0,\ldots,x_6$ be
\[
                   u,-v,a,b,-c,\mp d,z .
\]
The contact is now $2^-=7$. For the trial on $0$ and $7$ we have
$\rho=[1,6]=L-v<0$ and $v-L<z$, since $L+z=n+1$. The fourth line of
\eqref{eq:rules} for $-\alpha,-\rho,-\beta$ fails, so this trial is
not clean. We show that $2^-=7$ is the only contact in the block
$0,\ldots,7$.

At distance three a contact needs a low singleton, and the
singletons $-v$ and, in the second case, $-c$ are high. At distance
four the signs required by \Cref{lem:fourcontact} occur for the steps
$-v,a,b,-c$, and in the first case for $b,-c,-d,z$. The first would
need $v+c-P=n+1$, but $v+c-P<v$. The second would need
$b+z-c-d=n+1$, but this sum is $z-m\le (n-3)-2=n-5$. At distance five the
steps $u,-v,a,b,-c$ begin and end with different signs, and the next
five steps have the sum $L-v$, which lies strictly between $1-n$ and
$0$. The sums of the first six, the last six and all seven steps are
\[
                      u+L-v,\qquad n+1-v,\qquad n+1+u-v ,
\]
and they lie strictly between $1-n$ and $n-1$ because $v>u+a$ and
$a>L$.

In particular $\tau=n+1+u-v>0$, so the edge of $D$ at $v_7$ leads to
the label $7^-$, which is not $2$. The labels $0$, $1$ and $6$ form
no contact in the block. Hence the trial is clean, a contradiction.

\subhd{A doublet before $a$}
Let $x_0,\ldots,x_7$ be
\[
                         s,-u,-v,a,b,-c,\mp d,z ,
\]
where $-u,-v$ is a doublet of size $J=u+v$. The contact is now
$3^-=8$. The doublets $-u,-v$ and $a,b$ are adjacent, and $J\ne P$.
If $J>P$, the remark after \Cref{lem:dd} gives $c>P$, which is false.
Hence $J<P$, and the same remark gives $s>J$. By
\Cref{lem:shortfirst}, $1^-$ or $2^-$ precedes $3^-=8$ in the
exterior of the block $0,\ldots,3$, so one of them is among
$4,\ldots,7$.

A contact $i^-=j$ with $i<j$ at distance three, four or five begins
with a positive step, by \eqref{eq:contacts} and
\eqref{eq:fivecontact}, and there is none at distance two. The steps
$x_1$ and $x_2$ are negative. The only remaining possibility is
$1^-=7$. The sum of the six steps $x_1,\ldots,x_6$ is $L-J$, which
lies strictly between $1-n$ and $n-1$, so $17$ is not a contact. This
is a contradiction.
\end{proof}

\begin{lemma}\label{lem:peak}
\begin{enumerate}
\item Let $-h$ be a high singleton between two doublets $a,b$ and
$c,d$ of sizes $P$ and $Q$, so that five consecutive steps are
$a,b,-h,c,d$. Then
\begin{equation}\label{eq:peak}
                    h>P+c\qquad\text{and}\qquad h>b+Q .
\end{equation}
\item Of two adjacent doublets, the one of the smaller size lies
between two doublets.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Here $\rho=b+c-h<0$. By \Cref{lem:no5} the fourth line of
\eqref{eq:rules} holds for $-\alpha,-\rho,-\beta$, and it reads
$h-b-c>\max(a,d)$.

(ii) In the notation of \Cref{lem:dd} let $P>Q$. By \Cref{lem:no5}
the case (b) of that lemma does not occur, so \eqref{eq:valley}
holds and $z>Q$. Suppose that $z$ is a singleton, followed by $-w$.
The five steps $b,-c,-d,z,-w$ have $\rho=z-Q>0$ and
$\alpha+\rho=b+z-Q>n$, against the second line of \eqref{eq:rules}.
Hence $z$ is the first step of a doublet.
\end{proof}
\Needspace{9\baselineskip}
\section{The end of the proof}\label{sec:end}

\begin{lemma}\label{lem:nolow}
There is no low singleton.
\end{lemma}

\begin{proof}
A low singleton is the middle one of three consecutive singletons
that lie between two doublets. After a change of all signs we have
steps
\[
                       a,b,-h,w,-k,c ,
\]
where $a,b$ is a doublet of size $P$, the singletons $-h$ and $-k$
are high, and $h+k-w=n+1$. Let $-x$ be the step before $a$. Then
$x\ne P$.

The labels at the two ends of the four steps $-x,a,b,-h$ form no
contact. By \Cref{lem:fourcontact} a contact would mean
$x+h-P=n+1$. The five steps $-x,a,b,-h,w$ would then have
$\rho=P-h<0$, and by \Cref{lem:no5} the second line of
\eqref{eq:rules} would hold for $-\alpha,-\rho,-\beta$. It reads
$x+h-P<n$.

\subhd{The step $-x$ is a singleton}
Suppose that $-x$ is the second step of a doublet $-u,-x$ of size
$J$. The doublet $a,b$ is followed by a singleton, so $J<P$ by
\Cref{lem:peak}(ii). Let $y$ be the step before $-u$. Read
backwards, the six steps
\[
                       -h,b,a,-x,-u,y
\]
are those of \Cref{lem:dd}, with the doublets $b,a$ and $-x,-u$ of
sizes $P>J$. By that lemma and \Cref{lem:no5},
\[
                     P>x+h\qquad\text{and}\qquad a>J .
\]
Let $x_0,\ldots,x_6$ be
\[
                       -u,-x,a,b,-h,w,-k .
\]
For the trial on $0$ and $7$ we have $\rho=[1,6]=P-x-h+w$. This is
positive because $P>x+h$, and less than $k$ because $h+k-w=n+1$ and
$P-x<n$. The fourth line of \eqref{eq:rules} fails, so the trial is
not clean.

Up to distance five the only contact in the block $0,\ldots,7$ is
$4^+=7$: the singleton $-h$ is high, the labels $1$ and $5$ form no
contact by the preceding paragraph, and \Cref{lem:no5} applies. The
sums of the first six, the last six and all seven steps are
\[
                  P-J-h+w,\qquad P-x-n-1,\qquad P-J-n-1 .
\]
They lie strictly between $1-n$ and $n-1$, because $w<h$, $P-x>h$,
and $P\ge J+4$ as $a>J$. Hence $4^+=7$ is the only contact in the block. Since
$\tau=P-J-n-1<0$, the edge of $D$ at $v_7$ leads to the label $7^+$,
which is not $4$. The trial is clean, a contradiction.

\subhd{The bound $x<P$}
Suppose that $x>P$, and let $x_0,\ldots,x_6$ be
\[
                         -x,a,b,-h,w,-k,c .
\]
For the trial on $0$ and $7$ we have $\rho=[1,6]=P-n-1<0$, and the
second line of \eqref{eq:rules} for $-\alpha,-\rho,-\beta$ would read
$x+n+1-P<n$. The trial is therefore not clean.

Up to distance five the only contact in the block is $3^+=6$: the
singletons $-h$ and $-k$ are high, and the labels $0$ and $4$ form no
contact by the second paragraph of the proof. The sums of the first six and of the last
six steps are $P-x-n-1$ and $P+c-n-1$. The first lies strictly
between $1-2n$ and $-n-1$, and the second strictly between $1-n$ and
$n-1$. Suppose that $07$ is a contact. If $0^-=7$, then
\Cref{lem:direct}(ii) gives $1^+\in\set{2,\ldots,6}$. If $0^+=7$, it
gives $6^+\in\set{1,\ldots,5}$. Both are false, because the label $1$
forms no contact in the block and $6^-=3$. Hence $3^+=6$ is the only
contact in the block. Since $x_6=c>0$, any edge of $D$ on $V$ at
$v_6$ would lead to the label $6^+$, by the observation after
\Cref{lem:marks}. As $6^-=3$, such an edge cannot join $v_6$ to
$v_3$. Thus the trial is clean, a contradiction.

\subhd{The contradiction}
By the first step, $-x$ is a singleton. It is next to the doublet
$a,b$, so it is high. If it lay between two doublets,
\eqref{eq:peak} would give $x>P$. Hence it is the last of three
consecutive singletons, and with a suitable numbering
$x_0,\ldots,x_7$ are
\[
                      -z,u,-x,a,b,-h,w,-k ,
\]
where $z+x-u=n+1$ and $h+k-w=n+1$. Here $0^+=3$ and $5^+=8$.

Consider the trial on $0$ and $5$. It has $\tau=P-n-1<0$. The only
contact in the block $0,\ldots,5$ is $0^+=3$, and the edge of $D$ at
$v_0$ leads to the label $0^-$, so the trial is clean. Moreover
$-\tau<z$, because $z=n+1+u-x$ and $x<P$, and $-\tau<n-b$. By the
criterion in the proof of \Cref{lem:normal} all four second marks are
exterior, with the labels
\[
                     1^+,\qquad 0^-,\qquad 5^+=8,\qquad 4^+
\]
for $X$, $A$, $B$, $Y$. By \Cref{lem:first} one of $1^+$, $0^-$,
$4^+$ is $6$ or $7$, and since $1^+\prec 0^-$ by \eqref{eq:adj}, this
holds for $1^+$ or for $4^+$. The labels $4$ and $6$ form no contact,
and neither do $4$ and $7$, because $-h$ is high. The labels $1$ and
$6$ form no contact by \Cref{lem:no5}. The sum of the six steps
$x_1,\ldots,x_6$ is
\[
                          u-x+P-h+w ,
\]
which lies strictly between $1-n$ and $n-1$ because $u<x<P$ and
$w<h$. So $1$ and $7$ form no contact either, a contradiction.
\end{proof}

\begin{lemma}\label{lem:seven}
Singletons and doublets alternate around $U$. Reverse $V$, if
necessary, so that the singletons are positive. Then for every seven
consecutive steps
\[
                   h,-a,-b,k,-c,-d,l
\]
that begin with a singleton, with $P=a+b$ and $Q=c+d$,
\begin{equation}\label{eq:last}
                       h+k<n+P,\qquad k+l<n+Q ,
\end{equation}
and
\begin{equation}\label{eq:seven}
             0^-=7,\qquad h+k+l-P-Q=n+1 .
\end{equation}
No two of the labels $0,\ldots,7$ other than $0$ and $7$ form a
contact.
\end{lemma}

\begin{proof}
By \Cref{lem:nolow} every singleton is high, and by \Cref{lem:low} it
lies between two doublets. By \eqref{eq:peak} its absolute value
exceeds the sizes of both. A doublet next to a singleton is not
adjacent to a second doublet. Indeed, if its size were the smaller
one, \Cref{lem:peak}(ii) would place it between two doublets. If its
size were the larger one, \Cref{lem:dd} would make it exceed the
absolute value of the singleton. As singletons exist, it follows that
singletons and doublets alternate around $U$. Since the runs
alternate in sign, all singletons have the same sign.

For the seven steps of the statement, \eqref{eq:peak} gives
\[
        h>P,\qquad k>P+c,\qquad k>b+Q,\qquad l>Q .
\]
The five steps $h,-a,-b,k,-c$ have $\rho=k-P>0$, and the five steps
$-b,k,-c,-d,l$ have $\rho=k-Q>0$. The second and the third line of
\eqref{eq:rules} give \eqref{eq:last}.

Consider the trial on $0$ and $7$. Here $\rho=[1,6]=k-P-Q$, because
$-n<k-P-Q<n$. If $\rho>0$, then $\rho+h<n$ and $\rho+l<n$ by
\eqref{eq:last}, and the first line of \eqref{eq:rules} fails. If
$\rho<0$, then $-\rho<P<h$, and the fourth line for
$-\alpha,-\rho,-\beta$ fails. Hence the trial is not clean, and some
two of the labels $0,\ldots,7$ form a contact.

At distance three there is none, since the singleton $k$ is high. At
distance four \Cref{lem:fourcontact} would need $h+k-P=n+1$ or
$k+l-Q=n+1$, against \eqref{eq:last}. At distance five there is none
by \Cref{lem:no5}. The sums of the first six and of the last six
steps are $h+k-P-Q$ and $k+l-P-Q$. They are positive and less than
$n-Q$ and $n-P$. Hence $07$ is a contact, and it is the only one in
the block. If $0^+=7$, then \Cref{lem:direct}(ii) gives
$1^-\in\set{2,\ldots,6}$, which is false. Hence $0^-=7$. The sum
$h+k+l-P-Q$ of the seven steps is positive, and less than $2n$ by
\eqref{eq:last}, so it equals $n+1$.
\end{proof}

We can now finish the argument. Reverse $V$, if necessary, so that
the singletons are positive. In the notation of \Cref{lem:seven},
$k>P+c\ge 6$. Hence $k\ge 8$, and $n\ge 11$ because $k\le n-3$. There
are therefore ten consecutive steps
\[
                       h,-a,-b,k,-c,-d,l,-e,-f,m
\]
that begin with a singleton, and the labels $0,\ldots,10$ are
distinct (Figure~\hyperlink{gp:fig:finish}{2}). Put $P=a+b$, $Q=c+d$
and $J=e+f$. \Cref{lem:seven}, applied at the labels $0,\ldots,7$
and at the labels $3,\ldots,10$, gives
\begin{equation}\label{eq:two}
   0^-=7,\qquad 3^-=10,\qquad h+k+l-P-Q=n+1,\qquad k+l+m-Q-J=n+1 .
\end{equation}

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:finish}{}%
\centering
\begin{tikzpicture}[x=1.14cm,y=1cm,
  nodev/.style={draw,circle,fill=white,inner sep=0pt,minimum size=16pt,
     font=\small},
  contact/.style={draw=ink,line width=1.05pt,-{Stealth[length=2.6mm]},
     shorten <=8pt,shorten >=8pt}]
  \draw[black!70,line width=.7pt] (-.42,0) -- (10.42,0);
  \draw[clay,line width=1.4pt] (0,0) -- (3,0);
  \draw[contact] (7,0) .. controls (6.1,1.8) and (.9,1.8) .. (0,0);
  \draw[contact,preaction={draw=white,line width=4pt,-}]
       (10,0) .. controls (9.1,1.8) and (3.9,1.8) .. (3,0);
  \node[text=ink,font=\small] at (2.1,1.68) {$0^-=7$};
  \node[text=ink,font=\small] at (7.9,1.68) {$3^-=10$};
  \foreach \i in {0,...,10} \node[nodev] at (\i,0) {$\i$};
  \foreach \i/\x in {0/h,1/{-a},2/{-b},3/k,4/{-c},5/{-d},6/l,7/{-e},8/{-f},9/m}
    \node[font=\small] at (\i+.5,-.35) {$\x$};
\end{tikzpicture}
\caption{The labels $0,\ldots,10$ on $U$ with the steps between
them, and the edges $v_7v_0$ and $v_{10}v_3$ of $V$.}
\end{figure}
\endgroup
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:finish}{}\fi

By \eqref{eq:peak}, $h>P$. \Cref{lem:shortfirst} for the steps
$h,-a,-b$ shows that $1^-$ or $2^-$ precedes $3^-=10$ in the exterior
of the block $0,\ldots,3$. One of $1^-$ and $2^-$ is therefore among
the labels $4,\ldots,9$. We show that this is false.

By \Cref{lem:seven} the labels $1$ and $2$ form no contact with the
labels $4,\ldots,7$. It remains to exclude their contacts with $8$
and $9$. The sum of the six steps $x_2,\ldots,x_7$ is
$k+l-Q-b-e$. It is positive, because $k>b+Q$ and $l>Q+e$ by
\eqref{eq:peak}, and less than $n-1$ by \eqref{eq:last}. By
\eqref{eq:two} the sums of the steps $x_1,\ldots,x_7$, of
$x_2,\ldots,x_8$ and of $x_1,\ldots,x_8$ are
\[
                  n+1-h-e,\qquad n+1-m-b,\qquad n+1-h-J .
\]
All three lie strictly between $1-n$ and $n-1$. By
\eqref{eq:contact} none of the four pairs is a contact. This
contradiction completes the argument of
\Cref{sec:steps,sec:three,sec:runs,sec:five,sec:four,sec:double,sec:end}:
the assumption that no trial is good is false.

\begin{proof}[Proof of \Cref{thm:spokes}]
Let $U$ be either rim. We have shown that some trial is good. By
\Cref{lem:trial} it gives perfect matchings $P$ and $Q$ of the form
\textup{(i)} or \textup{(ii)} with $2G-P-Q=R$, and by
\Cref{lem:parity} the multigraph $R$ has a proper
$4$-edge-colouring. Its four colour classes are perfect matchings of
$G$ with sum $R$. Together with $P$ and $Q$ they cover every edge of
$G$ exactly twice.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
Let $G$ be a cycle permutation graph and fix a display of $G$. For
rims of even length the theorem was proved in the Introduction. If
the rims have odd length $n$, then $n\ge 3$ because $G$ is loopless,
and \Cref{thm:spokes} applies.
\end{proof}
\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}
% Keep reference text explicit for source-based bibliography extractors.

\endgroup
\end{document}